\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=23mm,bottom=23mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,enumitem}
\usepackage{microtype,needspace,fancyhdr,tikz}
\usepackage{hyperref}
\definecolor{ink}{RGB}{19,40,57}
\definecolor{link}{RGB}{12,79,99}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={A Ceiling Bound for Weighted Edge Coloring of Bipartite Multigraphs},
 pdfauthor={Jialin He and Lingfeng Yu},
 pdfkeywords={weighted edge coloring, bipartite multigraphs, randomized rounding}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Ow}{\chi'_w}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Mtwo}{M_2}
\newcommand{\Rset}{\mathcal R}
\newcommand{\bad}{\nu}
\newcommand{\Tref}[1]{Theorem~\ref{#1}}
\newcommand{\Lref}[1]{Lemma~\ref{#1}}
\newcommand{\Sref}[1]{Section~\ref{#1}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=2pt,topsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\begin{document}
\setlength{\abovedisplayskip}{6.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A Ceiling Bound for Weighted Edge Coloring\\[2pt]
of Bipartite Multigraphs\par}
\vspace{10pt}
{\large Jialin He$^{1}$\qquad Lingfeng Yu$^{2}$\par}
\vspace{7pt}
{\small
$^1$\,School of Mathematical Sciences, Key Laboratory of MEA, and Shanghai Key Laboratory of PMMP,\\
East China Normal University, Shanghai 200241, China\\[2pt]
$^2$\,School of Mathematical Sciences, East China Normal University, Shanghai 200241, China\\[4pt]
Jialin He (corresponding author) \href{mailto:jlhe@math.ecnu.edu.cn}{\texttt{jlhe@math.ecnu.edu.cn}}\qquad
Lingfeng Yu \href{mailto:109610253@qq.com}{\texttt{109610253@qq.com}}\par}
\end{center}

\begin{abstract}
An edge coloring of a graph with edge weights in $(0,1]$ is feasible if the edges of each color incident with any vertex have total weight at most one. Let $D$ be the maximum weighted degree. We prove that every bipartite multigraph with sufficiently large $D$ admits a feasible coloring with $\lceil 2D\rceil$ colors. For rational weights, the proof gives a randomized algorithm with polynomial expected running time. We split the colors into two palettes. In the first, we adjust fractional assignments along paths so that selected light edges can share a color at both ends. In the second, we coordinate the colors left free at adjacent vertices. For arbitrarily large $D$, we construct simple bipartite graphs for which the minimum number of colors is $\lceil 2D\rceil>2D+1/2$.
\end{abstract}

\noindent\textbf{Keywords.} Weighted edge coloring, bipartite multigraphs, randomized rounding, local lemma.

\section{Introduction}\label{sec:intro}
Let $G$ be a finite bipartite multigraph with edge weights $w_e\in(0,1]$. A coloring $\varphi$ assigns one color to each edge. The \emph{load} of color $c$ at $v$ is the total weight of the incident edges colored $c$. A coloring is \emph{feasible} if
\[
                 \sum_{e\ni v:\,\varphi(e)=c}w_e\le1
                 \qquad\text{for every vertex $v$ and every color $c$.}
\]
Write $\Ow(G)$ for the minimum number of colors in a feasible coloring. Set
\[
 d_w(v)=\sum_{e\ni v} w_e,\qquad D=\max_{v\in V(G)}d_w(v).
\]
A color is \emph{free} at $v$ if no edge incident with $v$ uses it. An edge coloring is \emph{proper} if incident edges have distinct colors.

For unit weights, feasibility is equivalent to properness, so K\H{o}nig's edge coloring theorem gives $\Ow(G)=D$. At the other extreme, a star with $m$ edges of weight $1/2+\varepsilon$, where $0<\varepsilon\le1/2$, has $\Ow(G)=m$ and $2D=m(1+2\varepsilon)$. Thus the leading coefficient in a bound in terms of $D$ must be at least two. Feige and Singh~\cite{fs} proved the upper bound $\lceil 9D/4\rceil$. Gajjala and Khan~\cite[Theorem~D.3]{gk} obtained $(2+o(1))D$ colors for bipartite multigraphs. We show that for sufficiently large $D$, rounding $2D$ up suffices.

\begin{theorem}\label{main}
There is an absolute constant $D_0$ such that every finite bipartite multigraph $G$ of maximum weighted degree $D\ge D_0$ satisfies
\[
                              \Ow(G)\le\lceil 2D\rceil .
\]
For rational edge weights, a randomized algorithm finds such a coloring in expected polynomial time.
\end{theorem}

Feige and Singh~\cite{fs} conjectured that $2(\lfloor D\rfloor+1)-1$ colors suffice. Gajjala and Khan~\cite[Proposition~5.1]{gk} found a simple bipartite graph with $D=1.95$ requiring four colors. The next theorem gives counterexamples for arbitrarily large $D$ by taking $m$ odd. It also rules out the bound $\lfloor 2D+1/2\rfloor$.

\begin{theorem}\label{sharp}
For every integer $m\ge3$ there is a simple bipartite graph $G$ with
\[
       \frac m2<D<\frac m2+\frac14,\qquad
       \Ow(G)=m+1=\lceil2D\rceil .
\]
\end{theorem}

\para{Proof strategy.}
Call an edge \emph{heavy} if its weight exceeds $1/2$ and \emph{light} otherwise. Heavy edges at a vertex must have distinct colors. Any two light edges are compatible at a common endpoint. A difficulty arises when a light edge has few compatible heavy neighbors and few colors are free at both ends. We select such edges early and treat them together with the heavy edges.

\Needspace{6\baselineskip}
We split the colors into two palettes. Consider a vertex with exactly as many edges under consideration as colors. If we use the first palette properly and leave one of its colors free there, the remaining edges outnumber the colors of the second palette. We must then find two edges that can share a color in one of the palettes. For a light edge $xy$ still uncolored, suppose that in a partial proper coloring with the first $N$ colors, the sets $\mathcal L_x,\mathcal L_y$ of colors used on light edges at its ends both have size greater than $N/2$. Then
\[
       |\mathcal L_x\cap\mathcal L_y|\ge|\mathcal L_x|+|\mathcal L_y|-N>0.
\]
Any color in the intersection can accommodate $xy$ at both ends. Equality at $N/2$ would allow the two sets to be disjoint. A key step is to adjust the proportions of heavy and light edges along paths so as to obtain a strict majority at both ends simultaneously.

\Sref{sec:overview} reduces \Tref{main} to two lemmas. Sections~\ref{sec:class}--\ref{sec:first} construct the first coloring. \Sref{sec:second} coordinates the free colors in the second palette, with the estimates for very small weights deferred to Appendix~\ref{app:tiny}. We analyze the running time in \Sref{sec:alg} and prove \Tref{sharp} in \Sref{sec:lower}.

\section{Selecting edges and completing the coloring}\label{sec:overview}
Fix $M=\lceil2D\rceil$. Throughout the proof of \Tref{main}, $D$ is sufficiently large and all asymptotic estimates are uniform over the input graph, its vertices and its edges.

Whenever two parallel edges have total weight at most one, replace them by a single edge of that weight. This preserves every weighted degree. Giving the original pair the color of the merged edge preserves every load. Repeat until no such pair remains. In particular, the light edges now form a simple graph. We continue to write $G$ for the resulting graph. We identify an edge set $A$ with its spanning subgraph and write $d_A(v)$ for the number of its edges incident with $v$, counting multiplicities.

\subsection{Two ways of counting colors at a vertex}\label{sec:accounts}
We first estimate the demand for colors at a vertex $v$ by charging each incident edge $e$ a fractional cost of $2w_e$. The factor two puts weight and color count on the same scale, since $\sum_{e\ni v}2w_e=2d_w(v)\le M$. The charge $2w_e$ can be fractional even though each edge receives a single color. A proper coloring uses exactly one distinct color per incident edge. To compare these counts, define the \emph{excess} of a heavy edge $g$ and the \emph{deficit} of a light edge $e$ by
\begin{equation}\label{compat}
 r_g=2w_g-1,\qquad z_e=1-2w_e,\qquad
 1-w_g-w_e=(z_e-r_g)/2 .
\end{equation}
Two edges are \emph{compatible} if their weights sum to at most one. In particular, $g$ and $e$ are compatible exactly when $r_g\le z_e$.

Let $H_0$ be the set of heavy edges, let $P$ consist of the light edges selected so far by the rule in \Sref{sec:choose}, and put $H=H_0\cup P$. At a vertex $v$ write
\[
 h_v=\sum_{g\in H_0:\,g\ni v}r_g,\qquad
 Z_v=\sum_{e\in P:\,e\ni v}z_e,\qquad
 W_v=\sum_{e\notin H:\,e\ni v}w_e .
\]
Heavy edges at $v$ must all have different colors, so we charge them one unit each. For selected light edges we keep the charge $2w_e$, since they may share colors and we do not yet know which ones will do so. Replacing $2w_g$ by $1$ releases $r_g$ units, and the unselected edges account for $2W_v$ units. Thus the \emph{slack} in this count is
\begin{equation}\label{weighted}
 F_v:=M-d_{H_0}(v)-\sum_{e\in P:\,e\ni v}2w_e
     =M-2d_w(v)+h_v+2W_v\ge h_v+2W_v .
\end{equation}
In particular, $F_v$ bounds the weight still to be colored outside $H$ by $W_v\le F_v/2$.

A proper coloring of $H$ provides a useful benchmark. By K\H{o}nig's theorem, if $d_H(v)\le M$ everywhere, then we can properly color $H$ with the given colors. Each used color at a vertex then contains a single edge, so compatibility with a new edge can be checked against that edge alone. The local cost of requiring distinct colors is $d_H(v)$. Each $e\in P$ now costs $1$ instead of $2w_e$, an increase of $z_e$. The \emph{gap} between the supply of colors and this local demand is therefore
\begin{equation}\label{gap}
                     g_v:=M-d_H(v)=F_v-Z_v .
\end{equation}
This comparison does not assume that $H$ admits a proper $M$-edge-coloring. If $g_v<0$, we must save at least $-g_v$ colors by allowing edges to share. Call $v$ \emph{critical} if $g_v=0$. Even when $F_v>0$, a proper coloring at a critical vertex would leave no free color there.

\subsection{Which light edges to select}\label{sec:choose}
Two independent uniform subsets of an $M$-element palette, of sizes $a$ and $b$, have expected intersection size $ab/M$. This suggests using $F_uF_v/M$ to decide when it is worth looking for common free colors at the ends of $uv$. We take
\[
 n=2^{\lfloor(\log_2 D)/36\rfloor},\qquad n^{36}\le D<(2n)^{36}.
\]
Call $v$ \emph{large} if $F_v>n^{28}$ and \emph{small} if $F_v<n^9$. With one end large and neither end small, $F_uF_v/M\ge n^{37}/M=\Omega(n)$, which grows faster than $\log D$ as needed in \Sref{sec:second}. The power of two allows repeated bisection of the first palette. Any power of two of order $D^{1/36}$ gives the same asymptotic estimates.

Where free colors are scarce, a light edge $e$ may instead have to share a color with a heavy edge $g$. For the final greedy step we require $r_g\le z_e/2$, leaving capacity at least $z_e/4$ by \eqref{compat}. Write
\[
 \bad_v(s)=|\{g\in H_0:g\ni v,\ r_g>s\}|\qquad(s\ge0).
\]
Thus $\bad_v(z_e/2)$ counts the heavy edges at $v$ excluded by this requirement.

Start with $P=\varnothing$. For each remaining light edge $e=uv$, test both ordered pairs $(x,y)=(u,v),(v,u)$ against the following table. A qualifying pair permits us to add $e$ to $P$ with direction $x\to y$. We call $x$ its tail and $y$ its head. The head is the endpoint at which we counted heavy edges.
\begin{center}
\begin{tabular}{cll}\toprule
Type & Slack before selection & Test at the head $y$\\\midrule
I & $F_x,F_y\le n^{28}$ & $\bad_y(z_e/2)\ge M/16$\\
II & $F_x>n^{28},\ F_y<n^9$ & $\bad_y(z_e/2)\ge n^{27}$\\\bottomrule
\end{tabular}
\end{center}
At each step select any eligible edge, fix its type and direction, and decrease $F_v$ by $2w_e$ at each end. Stop when neither direction of any remaining edge qualifies. From now on, slack and vertex size refer to this final state. For each remaining edge with neither end large, fewer than $M/8$ incident heavy edges in total fail the test $r_g\le z_e/2$ at the two ends. For a large--small pair, the type~II threshold is of smaller order than the slack at the large end.

By \eqref{gap} we need to control the extra cost $Z_v$ of insisting on distinct colors. We will also need a sharper estimate for the part $Z_v^-=\sum_{x\to v} z_{xv}$ contributed by incoming edges. Here and below $z_{xy}$ denotes the deficit of the unique light edge $xy$ when it exists.
\begin{lemma}\label{cost}
Each vertex is incident with at most $2n^{28}$ type~I edges and is the head of at most $2n^9$ type~II edges. The deficits of type~I and type~II edges are $O(n^{-8})$ and $O(n^{-18})$, respectively. At every vertex $v$,
\[
                   Z_v^-=O(n^{-8})h_v,\qquad Z_v=O(n^{20}).
\]
\end{lemma}
\begin{proof}
Each of the $\bad_y(s)$ heavy edges counted at $y$ contributes at least $s$ to $h_y$. Hence
\[
 s\bad_y(s)
 =\sum_{\substack{g\in H_0:\,g\ni y\\r_g>s}}s
 \le\sum_{\substack{g\in H_0:\,g\ni y\\r_g>s}}r_g
 \le\sum_{g\in H_0:\,g\ni y}r_g=h_y .
\]
Put $s=z_e/2$. Using the selection test and $h_y\le F_y$ at the time of selection gives
\[
 \begin{array}{ll}
 \text{type I}& z_e\le32h_y/M\le32n^{28}/M=O(n^{-8}),\\
 \text{type II}& z_e\le2h_y/n^{27}<2n^{-18}.
 \end{array}
\]
Each selection therefore decreases the slack at both ends by $1-z_e\ge1/2$. The slack never becomes negative. It is at most $n^{28}$ just before the first incident type~I selection and less than $n^9$ just before the first incoming type~II selection. This proves the two counts. The initial slack is at most $M$, so $d_P(v)\le2M$. Summing first over incoming edges and then over all incident selected edges yields
\[
 Z_v^-\le\left(\frac{64n^{28}}M+\frac{4n^9}{n^{27}}\right)h_v,\qquad
 Z_v\le2n^{28}O(n^{-8})+2M O(n^{-18})=O(n^{20}).\qedhere
\]
\end{proof}

\subsection{The roles of the two palettes}\label{sec:tasks}
We now state the two lemmas on which \Tref{main} rests. \Lref{core} reduces the degree of the part still requiring a proper coloring. \Lref{empty} arranges the free colors of that coloring so that we can extend it to light edges outside $H$. In \Sref{sec:finish} we first deduce \Tref{main} from these lemmas. We then prove \Lref{core} in Sections~\ref{sec:class}--\ref{sec:first} and \Lref{empty} in \Sref{sec:second}.

Split the colors into disjoint palettes $\mathcal C_1,\mathcal C_2$ of sizes $N=n^{23}$ and $\Mtwo=M-N$. The first palette is much larger than the $O(n^{20})$ bound on $Z_v$ but much smaller than the slack of a large vertex. The choice $23$ balances the two errors in \Lref{ratio}.

We use the first palette to color a set $H^{(1)}$ and set aside some light edges $S_T$ that can later share colors. The remaining subgraph $H_2$ must admit a proper coloring from the second palette.
\begin{lemma}\label{core}
There is a partition $H=H^{(1)}\mathbin{\dot\cup} H_2\mathbin{\dot\cup} S_T$, with $S_T\subseteq P$, and a feasible coloring of $H^{(1)}$ from $\mathcal C_1$ with the following properties.
\begin{enumerate}
\item For $G_v=\Mtwo-d_{H_2}(v)$ we have $0\le G_v\le F_v+O(n^{20})$ at every vertex, and $G_v\ge0.99F_v$ whenever $F_v\ge n^9$.
\item Every proper coloring of $H_2$ from $\mathcal C_2$ extends to a feasible coloring of $H_2\cup S_T$ in which each edge of $S_T$ receives a color already used by $H_2$ at both ends. Moreover, $d_{S_T}(v)=O(n^{20})$ everywhere and $d_{S_T}(v)=0$ at large vertices.
\item If $F_v\ge n^9$, at most $O(n^{20})$ colors in $\mathcal C_1$ have load greater than $0.51$ at $v$ in the coloring of $H^{(1)}$.
\end{enumerate}
\end{lemma}

Part (i) and K\H{o}nig's theorem give a proper coloring of $H_2$ from $\mathcal C_2$. Every such coloring leaves exactly $G_v$ colors free at $v$. Which colors are free matters for the edges outside $H$. We partition these edges by the sizes of their endpoints. In the table, usage refers to the coloring of $H_2$.
\begin{center}
\begin{tabular}{cll}\toprule
Set & Endpoint sizes & Intended use of $\mathcal C_2$\\\midrule
$Q$ & At least one large, neither small & Free at both ends, with exceptions\\
$R$ & One large and one small & Free at the large end, used at the small end\\
$J$ & Neither large & Used at both ends\\\bottomrule
\end{tabular}
\end{center}
For $A=Q,R$ write $W_{vA}=\sum_{e\in A:\,e\ni v}w_e$. By \eqref{weighted} and the size thresholds,
\begin{equation}\label{product}
 W_{vQ}+W_{vR}\le W_v\le F_v/2,\qquad F_uF_v\ge n^{37}\quad(uv\in Q).
\end{equation}

Our second task is to leave common free colors for $Q$ while reserving enough colors for $R$. Call an edge of $Q$ \emph{tiny} if $w_e\le D^{-40}$. At most $D^{41}$ other edges of $Q$ meet any vertex, since their weights sum to at most $D$. The number of tiny edges at a vertex has no such bound, so we control the total weight of those that lose too many common colors. During the successive bisections in \Sref{sec:second}, we put a tiny edge into $Q^*$ the first time its supply of common colors falls below the required bound, as specified in \eqref{def:qstar}. The weight bound below lets us color $Q^*$ from the first palette by part (iii) of \Lref{core}.

\begin{lemma}\label{empty}
One can choose a proper coloring of $H_2$ from $\mathcal C_2$ and a set $Q^*$ such that
\[
 Q^*\subseteq\{e\in Q:w_e\le D^{-40}\},\qquad
 \sum_{e\in Q^*:\,e\ni v}w_e\le1/10\qquad(v\in V(G)),
\]
and extend this coloring feasibly to $H_2\cup(Q\setminus Q^*)$ by giving each new edge a color free at both ends in the coloring of $H_2$. After the extension, at least $\frac{11}{6}W_{vR}+0.007F_v$ colors of $\mathcal C_2$ remain free at each large vertex $v$.
\end{lemma}

\subsection{Completing the coloring}\label{sec:finish}

\begin{proof}[Proof of \Tref{main} assuming Lemmas~\ref{core} and~\ref{empty}]
Fix the partition and first-palette coloring given by \Lref{core}. Apply \Lref{empty} to the resulting $H_2$. The uncolored edges form four sets. We color $S_T$ first, then $Q^*$, and finally $R\cup J$ in a single order. The proofs of the two lemmas follow in Sections~\ref{sec:class}--\ref{sec:second}.

\para{Extending to $S_T$ and $Q^*$.}
Apply \Lref{core}(ii) to the chosen coloring of $H_2$. At each vertex, $S_T$ uses only colors used by $H_2$, whereas $Q\setminus Q^*$ uses only colors free there in $H_2$. The extensions therefore do not interfere.

For $Q^*$ we return to the first palette. Let $B_v^{(1)}$ be the set of colors in $\mathcal C_1$ with load greater than $0.51$ at $v$ in the original coloring of $H^{(1)}$. If $uv\in Q^*$, then $F_u,F_v\ge n^9$, so \Lref{core}(iii) gives
\[
             |B_u^{(1)}\cup B_v^{(1)}|=O(n^{20})=o(N).
\]
Give $uv$ any color outside this union in $\mathcal C_1$. Even if all exceptional edges at a vertex receive the same color, its final load there is at most $0.51+0.1<1$.

\Needspace{7\baselineskip}
\para{A common rule for $R$ and $J$.}
Order \emph{all} edges of $R\cup J$ by nonincreasing weight, breaking ties arbitrarily. Color them in this order from $\mathcal C_2$. For the current edge $e$, we first count forbidden colors at any endpoint $v$ that is not large. This count applies at both ends of an edge in $J$ and only at the small end of an edge in $R$.

Consider only colors $c$ used at $v$ by $H_2$ and unused there by $S_T$. The current load of such a color at $v$ is $w_{g_c}+L_v(c)$, where $g_c$ is the unique incident edge of $H_2$ colored $c$, and $L_v(c)$ is the load from earlier edges of $R\cup J$. Because the two palettes are disjoint and $Q\setminus Q^*$ uses colors free in $H_2$, there are no other contributions to this load. If $g_c$ is heavy, require $r_{g_c}\le z_e/2$. Then $w_{g_c}+w_e\le1$ by \eqref{compat}, and $w_{g_c}\le3/4$ since $z_e\le1$. Both bounds hold automatically if $g_c$ is light.

We impose one further condition on the earlier load, according to the weight of $e$.
\begin{itemize}[leftmargin=1.65em,itemsep=2pt,topsep=3pt,parsep=0pt]
\item If $w_e>1/8$, require $L_v(c)=0$. Every color excluded by this test contains an earlier edge of weight at least $w_e>1/8$, since $R$ and $J$ are ordered together.
\item If $w_e\le1/8$, require $L_v(c)\le1/8$. The new load is then at most $3/4+1/8+1/8=1$.
\end{itemize}
In either case, each color excluded by the last test has $L_v(c)>1/8$. Since $\sum_c L_v(c)\le W_v$, this costs at most $8W_v$ colors. Let $B_v(e)$ be the set of all colors excluded at $v$. By \Lref{core}(i),(ii) and $2W_v\le F_v$,
\begin{equation}\label{forbid}
 |B_v(e)|\le G_v+d_{S_T}(v)+\bad_v(z_e/2)+8W_v
          \le5F_v+O(n^{20})+\bad_v(z_e/2).
\end{equation}

\para{Case 1. Neither end is large ($e=uv\in J$).}
Neither direction passed the type~I test when selection stopped. Thus both $\bad_u(z_e/2)$ and $\bad_v(z_e/2)$ are less than $M/16$. Since $F_u,F_v\le n^{28}$, \eqref{forbid} gives
\[
 |B_u(e)\cup B_v(e)|\le M/8+O(n^{28})<\Mtwo .
\]
Any remaining color works at both ends.

\para{Case 2. One end is large ($e=xy\in R$).}
Let $x$ be large and $y$ small. The direction $x\to y$ failed the type~II test. Hence \eqref{forbid} gives
\[
                |B_y(e)|\le5n^9+O(n^{20})+n^{27}=O(n^{27}).
\]
At $x$ consider only colors left free by \Lref{empty}. No edge of $S_T$ or $J$ meets $x$, so the current load of such a color comes entirely from earlier edges of $R$. If the color cannot accommodate $e$, its load exceeds $2/3$. Indeed, for $w_e\le1/3$ the load exceeds $1-w_e\ge2/3$. For $w_e>1/3$, a single earlier light edge would be compatible with $e$, so there must be at least two earlier edges, each of weight at least $w_e>1/3$. Thus at most $3W_{xR}/2$ of the reserved colors are blocked. At least
\[
                 \left(\frac{11}{6}-\frac32\right)W_{xR}+0.007F_x>0.007n^{28}
\]
remain available at $x$, more than the number excluded at $y$.

This completes the greedy step. Restoring the merged parallel edges gives the required coloring of $G$. We analyze the running time in \Sref{sec:alg}.
\end{proof}

\section{Which light edges should share a color?}\label{sec:class}

We begin the proof of \Lref{core}, which we complete in \Sref{sec:first}. We will properly color a subgraph $H_1\subseteq H=H_0\cup P$ from the first palette, then add light edges that share colors to obtain $H^{(1)}$. After coloring $H_1$, there are $U_v=N-d_{H_1}(v)$ free colors at $v$ in the first palette. If we require all edges of $H\setminus H_1$ at $v$ to have distinct colors from the second palette, the local gap is $\Mtwo-d_{H\setminus H_1}(v)=g_v-U_v$. Thus at a critical vertex each unused color in the first palette leaves us one color short in the second.

To make up the difference, we set aside some edges of $P\setminus H_1$ to share colors. Write $b_v,i_v$ for the numbers of these edges leaving and entering $v$, respectively, and $H_2$ for what remains of $H\setminus H_1$. By \eqref{gap},
\begin{equation}\label{count}
 G_v=\Mtwo-d_{H_2}(v)=g_v-U_v+b_v+i_v=F_v-Z_v-U_v+b_v+i_v .
\end{equation}
It suffices to arrange $b_v\ge U_v-g_v$ to ensure $G_v\ge0$. At certain critical vertices, forming a set $B$, we will require $H_1$ to use the entire first palette. Then $U_v=g_v=0$ on $B$, so we can take $b_v=0$, but no incoming edge can use a free color there from the first palette.

\subsection{Two ways to share a color}

For $x\notin B$, classify the outgoing edges $x\to y$ of $P$ by their heads. If $y\notin B$, we plan to use a color from the first palette that is free at $y$ and already used at $x$. Only the incompatible heavy edges at $x$ matter. With $\kappa=1/1000$, take
\begin{equation}\label{ecand}
 \widehat E_x(B)=\{x\to y\in P:y\notin B,\ z_{xy}>0,\ \bad_x(z_{xy})\le(1-\kappa)M\}.
\end{equation}
If $y\in B$, we instead seek a color from the second palette already used at both ends. We limit the combined exclusions, taking $\rho=n^{-2}$ and
\begin{equation}\label{jcand}
 \widehat T_x(B)=\{x\to y\in P:y\in B,\ z_{xy}>0,\
          \bad_x(z_{xy})+\bad_y(z_{xy})\le(1-\rho)M\}.
\end{equation}
The margin $\rho M=\Theta(n^{34})$ covers the $N$ colors of the first palette and a further loss of $O(n^{20})$ colors.

We will allocate free colors in proportion to deficits. Write $k_v=d_P(v)$ and $z(S)=\sum_{e\in S}z_e$ for $S\subseteq P$. We say that $x$ has \emph{too few candidates} if
\[
 \max\{z(\widehat E_x(B)),z(\widehat T_x(B))\}<\rho Z_x.
\]
To avoid setting aside a whole edge for a very small deficit, start with $B=\{v:g_v=0,\ Z_v<1/100\}$. Put $\theta=1/10$. While a critical $x\notin B$ with $Z_x<\theta$ has too few candidates, add one such vertex to $B$ and recompute \eqref{ecand} and \eqref{jcand}. At termination let
\[
 Y=\{x\notin B:g_x=0,\ x\text{ has too few candidates}\}.
\]
Thus $Z_v<\theta$ on $B$, whereas $Z_v\ge\theta$ on $Y$, at least ten times the initial cutoff.

Outside $B\cup Y$, two cases allow $b_x=0$, as verified in \Sref{sec:conclude}. If $F_x\ge200Z_x$, then $g_x\ge0.995F_x$. If $Z_x<1/2$ and $g_x\ne0$, then $g_x\ge1$ by integrality and $g_x\ge-Z_x$. The remaining vertices form
\[
 X=\{x\notin B\cup Y:F_x<200Z_x,\quad(g_x=0\ \text{or}\ Z_x\ge1/2)\}.
\]
The next lemma lets us choose one of the two ways to share a color at each $x\in X$.
\begin{lemma}\label{abundant}
For every $x\in X$, at least one of the two candidate sets has total deficit at least $\rho Z_x$.
\end{lemma}
\begin{proof}
For critical vertices this follows from $x\notin Y$. We give an estimate valid at any stage of the construction of $B$. Suppose $x\notin B$ has too few candidates, $F_x\le200Z_x$ and $Z_x\ge1/100$. Let $I_x$ consist of the outgoing edges of positive deficit in neither candidate set. By \Lref{cost}, $Z_x^-=O(n^{-8})h_x=o(\rho Z_x)$, so
\begin{equation}\label{mass}
 z(I_x)\ge Z_x-Z_x^--2\rho Z_x\ge (1-3\rho)Z_x .
\end{equation}

For $x\to y\in I_x$, put $z=z_{xy}$. If $y\notin B$, failure of \eqref{ecand} gives $(1-\kappa)Mz<z\bad_x(z)\le h_x$. If $y\in B$, then $h_y\le F_y=Z_y<\theta$, so failure of \eqref{jcand} gives $(1-\rho)Mz<h_x+\theta$. Since $\rho\le\kappa$ and $\theta\le10Z_x$, the assumption $k_x<2\kappa M$ would give
\[
 z(I_x)\le\frac{k_x(h_x+\theta)}{(1-\kappa)M}
 \le\frac{2\kappa}{1-\kappa}(200+10)Z_x<\frac12 Z_x ,
\]
contrary to \eqref{mass}. The last inequality explains the choice of $\kappa$. Thus $k_x\ge2\kappa M$. Since $Z_x=O(n^{20})=o(M)$,
$\bad_x(z)\le d_{H_0}(x)=M-g_x-k_x\le(1-\kappa)M$.
Consequently all edges of $I_x$ enter $B$, for otherwise they would belong to $\widehat E_x(B)$. Exclusion from $\widehat T_x(B)$ now implies
\begin{equation}\label{reject}
 \bad_y(z)> k_x+g_x-\rho M\ge k_x-Z_x-\rho M=(1-O(\rho))k_x.
\end{equation}
As $z\bad_y(z)\le h_y<\theta$, each such deficit is at most $(1+O(\rho))\theta/k_x$. Summing at most $k_x$ terms and applying \eqref{mass} yields $Z_x\le(1+O(\rho))\theta<1/2$. This rules out every noncritical $x\in X$.
\end{proof}

Choose a qualifying set for each $x\in X$, partitioning $X$ into $X_E$ and $X_T$ accordingly. For $x\in X_T$ put $T_x^0=\widehat T_x(B)$. We refine the candidates for $X_E$ in \Sref{sec:path}. In either case we intend to set aside
\begin{equation}\label{demand}
 b_x=\lceil2Z_x\rceil\le 2Z_x+1\le102Z_x
\end{equation}
outgoing edges. Here $Z_x\ge1/100$, and the factor two leaves at least $Z_x$ after offsetting the term $-Z_x$ in \eqref{count}.

\subsection{Vertices with too few candidates}

For $x\in Y$ the stopping rule and the proof of \Lref{abundant} give $\theta\le Z_x\le(1+O(\rho))\theta$. To enable sharing at both ends in the first palette, we identify critical vertices at which roughly half the edges of $H$ are light.

\begin{lemma}\label{halves}
There is a set $Y\subseteq\Rset\subseteq Y\cup B$ such that every $v\in\Rset$ satisfies
\begin{equation}\label{half}
 F_v=Z_v=(1+O(\rho))\theta,\qquad k_v=d_P(v)=(1/2+O(\rho))M .
\end{equation}
For each $v\in\Rset$ we can choose a set $D_v$ of $\lfloor0.4M\rfloor$ outgoing type II edges such that every $v\to t\in D_v$ satisfies
\[
 t\in B,\qquad z_{vt}\ge\theta/M,\qquad \bad_t(z_{vt})\ge0.3M,\qquad
 v\in Y\ \Longrightarrow\ t\in\Rset .
\]
\end{lemma}
\begin{proof}
For $x$ added to $B$ after initialization, use $I_x$ just before its addition. For $x\in Y$ use $I_x$ at termination. In both cases \eqref{mass} and \eqref{reject} hold. For $x\to y\in I_x$ put $z=z_{xy}$. Both ends are critical. Using the failure of \eqref{jcand} and $h_x+h_y\le Z_x+\theta$ gives
\[
 (1-\rho)M<\bad_x(z)+\bad_y(z)\le 2M-k_x-k_y,\qquad
 (1-\rho)Mz<Z_x+\theta .
\]
The first inequality bounds $k_x+k_y$. Summing the second over $I_x$ and using \eqref{mass} bounds $k_x$ from below. Thus
\begin{equation}\label{klower}
 k_x+k_y<(1+\rho)M,\qquad
 k_x\ge (1-\rho)(1-3\rho)M\frac{Z_x}{Z_x+\theta}.
\end{equation}

For $x\in Y$, list the deficits in $I_x$ in decreasing order and pad with zeros to obtain $z_1,\dots,z_{k_x}$. By \eqref{reject}, $z_j\le L=\theta/(k_x-\rho M)$. Since $k_x\ge2\kappa M$, \eqref{mass} gives
\[
 \sum_{j=1}^{k_x}(L-z_j)
 \le \frac{k_x\theta}{k_x-\rho M}-(1-3\rho)\theta=O(\rho)\theta .
\]
For $j_0=\lceil0.95k_x\rceil$ we have $0.05k_x(L-z_{j_0})\le\sum_j(L-z_j)$. Thus the first $j_0$ deficits are at least $(1-O(\rho))\theta/k_x$. Their heads $y$ satisfy
$Z_y\ge h_y>(k_x-\rho M)z_{xy}\ge(1-O(\rho))\theta$,
so none belonged to the initial $B$. Let $\Rset$ be the union of $Y$ and all these heads. Apply \eqref{klower} to $x$ at termination and to $y$ just before its addition to $B$. Both $k_x$ and $k_y$ are at least $(1/2-O(\rho))M$. Their sum is less than $(1+\rho)M$, proving \eqref{half}.

For $v\in\Rset\cap B$, repeat the ordering argument for $I_v$ with $L=\theta/(k_v-\rho M)$. Since $Z_v\ge(1-O(\rho))\theta$, the sum of the differences from $L$ is still $O(\rho)\theta$. Thus at every $v\in\Rset$ the first $\lceil0.95k_v\rceil$ edges give at least $(0.475-o(1))M$ choices with $z_{vt}\ge\theta/M$ and $\bad_t(z_{vt})>k_v-\rho M\ge0.3M$. All enter $B$, and for $v\in Y$ their heads belong to $\Rset$ by construction. By \Lref{cost} at most $2n^{28}=o(M)$ choices are of type I. This leaves enough type II edges for $D_v$.
\end{proof}

\section{Giving light edges a strict majority of colors}\label{sec:path}

If every edge of $H$ received the same share $\tau=N/M=\Theta(n^{-13})$ in $H_1$, the heavy edges at each $v\in\Rset$ would account for about $N/2$ colors by \eqref{half}. At selected vertices we will reduce the heavy shares along paths and make up the difference with light edges. In \Sref{sec:first} we round the resulting shares to zero or one.

\subsection{Initial shares and free colors}

Uniform shares leave $N-\tau d_H(v)=\tau(F_v-Z_v)$ free colors at $v$ in the fractional solution. This quantity may be negative. We reduce the light shares in proportion to the deficits to cancel the negative term, and the heavy shares according to the excesses to leave room for sharing. Put
\[
 \pi_e^0=\begin{cases}
   \tau-\min\{\tau,r_e/n\},&e\in H_0,\\
   \tau(1-4z_e),&e\in P .
 \end{cases}
\]
For $e\in P$, \Lref{cost} gives $z_e=O(n^{-8})$, so $\pi_e^0\ge\tau/2$. The initial fractional number of free colors is
\begin{equation}\label{u0}
 u_v^0:=N-\sum_{e\in H:\,e\ni v}\pi_e^0
       =\tau(F_v+3Z_v)+\sum_{g\in H_0:\,g\ni v}\min\{\tau,r_g/n\}.
\end{equation}
The factor $4$ changes the coefficient of $Z_v$ from $-\tau$ to $3\tau$. The total reduction on heavy edges is at most $h_v/n\le F_v/n$. Hence
\[
 0\le u_v^0\le(\tau+1/n)F_v+3\tau Z_v,\qquad
 g_v=0\ \Longrightarrow\ u_v^0=O(Z_v/n).
\]

When we spread $z_{xy}$ over the free colors at $y$, we need to control both the total for one edge over up to $N$ colors and the total for one color over all incoming edges.
\begin{lemma}\label{ratio}
The following bounds hold for each edge $x\to y$ of $P$ and for each vertex $y$, respectively.
\[
 N\frac{z_{xy}}{u_y^0}=O(n^{-3}),\qquad
 \sum_{x\to y}\frac{z_{xy}}{u_y^0}=O(n^{-3}).
\]
If $u_y^0=0$, then $Z_y=0$ by \eqref{u0}, and we set the ratios to zero.
\end{lemma}
\begin{proof}
Let $z=z_{xy}>0$. Each heavy edge counted by $\bad_y(z/2)$ contributes at least $\min\{\tau,z/(2n)\}$ to \eqref{u0}. By the selection rules in \Sref{sec:overview} and \Lref{cost},
\[
 \frac{z}{u_y^0}\le\begin{cases}
 (16/M)\max\{z/\tau,2n\}=O(n^{-31}),&\text{type I},\\
 2n/n^{27}=2n^{-26},&\text{type II, since }z/(2n)=O(n^{-19})<\tau .
 \end{cases}
\]
Multiply by $N=n^{23}$ for the first bound. For the second, sum over at most $2n^{28}$ incoming edges of type I and $2n^9$ of type II.
\end{proof}

These estimates explain our choice of $N$. If $N=\Theta(n^a)$ with $22\le a\le24$, then $n^{-19}=o(\tau)$ still holds. The type I contribution to the sum is $O(n^{20}/N+n^{-7})$ and the type II bound for one edge is $O(N/n^{26})$. Both are $o(\rho)$ for $22<a<24$. Taking $N=n^{23}$ balances the two leading terms at $n^{-3}$.

\subsection{Finding paths for the adjustments}

Let $m_t$ count the edges entering $t$ from all the sets $D_v$ of \Lref{halves}. Each such edge is of type II and certifies that at least $0.3M$ heavy edges at $t$ have excess at least $\theta/M$. Thus \Lref{cost} and \eqref{u0} give
\begin{equation}\label{head}
 m_t\le2n^9,\qquad
 m_t>0\ \Longrightarrow\ u_t^0\ge0.3M\min\{\tau,\theta/(nM)\}
                                    =0.3\theta/n .
\end{equation}

Reserve the edges of $D_v$ for the final correction. Removing about $0.4M$ edges at each $v\in\Rset$ gives a cut bound near $0.4M$ below, while only about $0.1M$ light edges remain there. Also delete heavy edges whose shares might be too small to reduce. Set
\[
 K=H\setminus\left(\bigcup_{v\in\Rset} D_v\ \cup\
             \{g\in H_0:r_g\ge n\tau/2\}\right).
\]
Every edge of $K$ has initial share at least $\tau/2$. If $j_v$ counts the deleted heavy edges at $v$, then $\tau j_v\le2u_v^0$ by \eqref{u0}.

To account for degree discrepancies in cuts, add a vertex $\omega$ to the undirected graph $K$ and join each $t\notin\Rset$ to $\omega$ by $|M-d_K(t)|$ dummy edges. Give each edge unit capacity and take $\Rset\cup\{\omega\}$ as terminals. To reduce the total share of heavy edges at a selected vertex, we need many paths that begin with a heavy edge there. For $\Rset=\varnothing$ take the empty family.
\begin{lemma}\label{paths}
In polynomial time we can find a multiset of paths of weight $1/2$ joining distinct terminals, with no internal terminal and total weight at most $1$ on any edge. At each $v\in\Rset$, paths starting at $v$ with a heavy edge have total weight at least $0.28M$.
\end{lemma}
\begin{proof}
Fix $v\in\Rset$. By \eqref{half} and \eqref{u0}, $u_v^0=O(1/n)$ and $j_v=o(M)$, so $d_K(v)=M-\lfloor0.4M\rfloor-m_v-j_v=(0.6+o(1))M$. Let $W$ meet the terminal set only in $v$, and write $\partial W,\partial_K W$ for the cuts in the network and in $K$. Give vertices on opposite sides of $K$ signs $\varepsilon_t=1,-1$, respectively. Internal edges cancel, giving $|\sum_{t\in W}\varepsilon_t d_K(t)|\le|\partial_K W|$. The dummy edges pay for replacing each $d_K(t)$ other than $d_K(v)$ by $M$. Thus
\[
\begin{aligned}
 |\partial W|&=|\partial_K W|+\sum_{t\in W\setminus\{v\}}|M-d_K(t)|\\
 &\ge\left|\varepsilon_vd_K(v)+M\sum_{t\in W\setminus\{v\}}\varepsilon_t\right|
 \ge\operatorname{dist}(d_K(v),M\mathbb Z)\ge0.39M .
\end{aligned}
\]
Double all capacities so that each nonterminal has even incident capacity. By the Cherkassky--Lov\'asz free multiflow theorem and its algorithmic version~\cite[Theorems 1 and 3]{ikn}, applied to the laminar family of singleton terminals, we can find an integral multiflow simultaneously attaining the minimum cut between each terminal and all the others. Its simple paths have no internal terminal, since splitting there would increase the total flow. Decompose into unit paths and halve their weights. The total weight at $v$ is at least $0.39M$, and at most $k_v-|D_v|\le0.11M$ can start with a light edge.
\end{proof}

\subsection{Which vertices to adjust together}

Adjustments from opposite ends of a path can cancel. Let $d_{vw}=d_{wv}$ be the total weight of paths joining terminals $v,w$, with $d_{vv}=0$. For $v\in\Rset$ we have $\sum_wd_{vw}\le M$ by capacity, with at most $2M$ nonzero terms, since every path has weight $1/2$.

\phantomsection\label{sec:mt}We use the Moser--Tardos algorithmic local lemma~\cite{mt}. For bad events determined by independent trials, write $E'\sim E$ when distinct events share a trial. If there are $0<x_E<1$ such that
\[
                 \Pr(E)\le x_E\prod_{E'\sim E}(1-x_{E'}),
\]
repeatedly resampling the trials of a currently true bad event eliminates all bad events in at most $\sum_E x_E/(1-x_E)$ expected resamplings. For dependency degree $d=D^{O(1)}$ and probabilities smaller than every fixed inverse power of $D$, take $x_E=1/(2d+2)$, as the product is at least $1/2$. In successive rounds we fix all earlier outcomes.

To limit cancellation, we bound the path weight between selected vertices while retaining enough candidates.
\begin{lemma}\label{active}
There exists $A\subseteq\Rset$ with $\sum_{w\in A}d_{vw}<M/10$ for each $v\in A$ and the following properties.
\begin{enumerate}
\item For each $x\in Y$, at least $0.001M$ edges of $D_x$ have heads in $A$.
\item For each $x\in X_E$, deleting from $\widehat E_x(B)$ all edges with heads in $Y\setminus A$ retains at least $0.004$ times the original total deficit.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose independent Bernoulli variables $\sigma_v$ of mean $1/100$ for $v\in\Rset$. The expected weight from a fixed $v$ to sampled vertices is at most $M/100$. Put
\[
 f_v=\sigma_v\left(1-\frac{10}M\sum_{w\in\Rset}d_{vw}\sigma_w\right)_+,
 \qquad A=\{v\in\Rset:f_v>0\},
\]
where $(a)_+=\max\{a,0\}$. Thus $\sum_{w\in A}d_{vw}<M/10$ for $v\in A$. Writing $\ind$ for an indicator, we have by independence and $d_{vv}=0$
\[
 0\le f_v\le\ind_{\{v\in A\}},\qquad
 \mathbb E f_v\ge \frac1{100}\left(1-\frac{10}{100M}\sum_{w\in\Rset}d_{vw}\right)\ge0.009 .
\]

Using $f_y$ to bound the indicator from below makes the influence of a neighbor proportional to its path weight. For $x\in Y$ and $x\in X_E$, respectively, consider
\[
 \sum_{x\to y\in D_x} f_y,\qquad
 \sum_{\substack{x\to y\in\widehat E_x(B)\\ y\in Y}}z_{xy}f_y
 +\sum_{\substack{x\to y\in\widehat E_x(B)\\ y\notin Y}}z_{xy}.
\]
All heads in the first sum lie in $\Rset$. In the second expression all edges to vertices outside $Y$ survive. Heads are distinct within each expression since $P$ is simple. Let $c_y$ be the weight of the term at $y$, including constant terms, or zero if absent. With $s=\sum_y c_y$, the expectation is at least $0.009s$. Changing $\sigma_w$ affects the sum by at most $c_w+(10/M)\sum_{y\in\Rset}c_y d_{yw}$. Both row and column sums of $(d_{yw}/M)_{y,w\in\Rset}$ are at most one. By Cauchy--Schwarz,
\[
 \sum_{w\in\Rset}\left(\sum_{y\in\Rset} c_y\frac{d_{yw}}M\right)^2
 \le\sum_{w,y\in\Rset}c_y^2\frac{d_{yw}}M\le\sum_y c_y^2 .
\]
By the triangle inequality the squared influence bounds sum to at most $121\sum_y c_y^2$. The bounded differences inequality bounds the probability of falling below $0.004s$ by $\exp(-2(0.005s)^2/(121\sum_y c_y^2))$. In the first case $s=\lfloor0.4M\rfloor$ and all nonzero coefficients are one. In the second, $s\ge\rho Z_x\ge\rho/100$ and $\sum_y c_y^2\le s\max_y c_y=O(n^{-8})s$. The failure probabilities are thus at most $\exp(-\Omega(M))$ and $\exp(-\Omega(n^6))$, respectively.

Each weighted sum involves $O(D)$ heads, each depending on $O(D)$ trials. Conversely a trial affects $O(D)$ heads and each occurs in $O(D)$ sums, by symmetry of $d_{yw}$ and $d_P(y)\le2M$. The dependency degree is $O(D^4)$. The local lemma gives all the bounds $0.004s$ simultaneously, and $0.004\lfloor0.4M\rfloor\ge0.001M$.
\end{proof}

We now require every color of the first palette to be used at every vertex of $B_*=B\cup(Y\setminus A)$. For $x\in X_E$ we must delete candidates entering $B_*$, since no first-palette color will be free there. By \Lref{active},
\[
 E_x^0=\{x\to y\in\widehat E_x(B):y\notin Y\setminus A\}
      =\widehat E_x(B_*),\qquad
 s_x=z(E_x^0)\ge0.004\rho Z_x .
\]
For $x\in X_T$ keep $T_x^0=\widehat T_x(B)$ without adding any candidates.

\subsection{Alternating adjustments along paths}

Take $\lambda=1/n$, so $\rho=o(\lambda)$ and the adjustment dominates the error in \eqref{half}. Let $a_v=\ind_{\{v\in A\}}$, including $a_\omega=0$. For a path of weight $q=1/2$ and length $l$ from $v$ to $w$, add to the share of its $i$th edge
\[
 -q\lambda\tau\bigl((-1)^{i-1}a_v+(-1)^{l-i}a_w\bigr).
\]
The terms alternate from the two ends. In the example below only $v$ belongs to $A$, and $\delta=q\lambda\tau$.
\begin{center}
\begin{tikzpicture}[x=2.15cm,y=1cm,pt/.style={circle,draw=ink,fill=white,minimum size=5.3pt,inner sep=0pt,line width=.65pt},every node/.style={font=\small}]
 \foreach \i/\j/\s/\c in {0/1/-/ink,1/2/+/link,2/3/-/ink,3/4/+/link}{
  \draw[line width=.85pt,\c] (\i,0)-- node[above=1pt,text=\c] {$\s\delta$} (\j,0);}
 \foreach \i in {0,1,2,3,4}{\node[pt] at (\i,0) {};}
 \node[left=3pt] at (0,0) {$v$};
 \node[right=3pt] at (4,0) {$w$};
 \foreach \i/\t in {0/{-\delta},1/0,2/0,3/0,4/{+\delta}}{
   \node[below=2pt,text=ink] at (\i,0) {$\t$};}
 \node[anchor=east,font=\footnotesize\sffamily] at (-.48,.29) {Edge change};
 \node[anchor=east,font=\footnotesize\sffamily] at (-.48,-.33) {Net change at vertex};
\end{tikzpicture}
\end{center}
\noindent Changes cancel at internal vertices. Let $\Delta_e$ be the total change on $e$, and $l_v=\sum_{e\in H:\,e\ni v}\Delta_e$ the sum over real edges only. Capacity gives $|\Delta_e|\le2\lambda\tau$, so $|l_v|\le2\lambda N$ on $\Rset$. At $v\in A$ each path starting with a heavy edge reduces the total heavy share by $q\lambda\tau$ from the $v$ end. Only an adjustment from the opposite end can offset this reduction. By \Lref{paths} and \Lref{active},
\begin{equation}\label{drop}
 \sum_{g\in H_0:\,g\ni v}\Delta_g\le-(0.28-0.10)M\lambda\tau=-0.18\lambda N .
\end{equation}
At an original vertex $v\notin\Rset$ the net change on real edges equals the negative of that on dummy edges. Since $M-d_K(v)=F_v-Z_v+j_v+m_v$,
\begin{equation}\label{outside}
 |l_v|\le2\lambda\tau |M-d_K(v)|
       \le2\lambda\tau(F_v+Z_v+j_v+m_v)=o(u_v^0).
\end{equation}
Indeed $\tau(F_v+Z_v)\le u_v^0$ and $\tau j_v\le2u_v^0$. If $m_v>0$, \eqref{head} gives $\lambda\tau m_v=O(n^{-5})$ and $u_v^0\ge0.3\theta/n$. All $o(u_v^0)$ estimates are uniform, with zero error when $u_v^0=0$.

\subsection{Restoring the totals with light edges}

To preserve \eqref{drop}, we correct only light shares. We want zero free colors on $B_*$ and the original fractional number on $Y\cap A$. Define the correction set and targets by
\[
 C=\Rset\cup\{v\in B\setminus\Rset:Z_v>0\},\qquad
 u_y^\star=\begin{cases}
 u_y^0,&y\in Y\cap A,\\
 0,&y\in C\setminus(Y\cap A).
 \end{cases}
\]
On $B_*\setminus C$ we already have $Z_v=u_v^0=0$. Each $x\in C$ distributes a total correction $t_x$ among its outgoing edges in proportions
\[
 q_{xy}=\begin{cases}
 1/\lfloor0.4M\rfloor,&x\in\Rset,\ x\to y\in D_x,\\
 z_{xy}/(Z_x-Z_x^-),&x\in C\setminus\Rset,\ x\to y\in P,\\
 0,&\text{otherwise}.
 \end{cases}
\]
On $\Rset$ the correction can be negative, so we spread it evenly over reserved edges untouched by the paths. Elsewhere we use the outgoing deficits. By \Lref{cost} and $h_x\le Z_x$ on $C$, the denominator $Z_x-Z_x^-\ge(1-o(1))Z_x$ is positive on $C\setminus\Rset$. Thus $\sum_y q_{xy}=1$. Subtracting the path adjustment and both outgoing and incoming corrections from $u_y^0$ must leave $u_y^\star$, so
\begin{equation}\label{fix}
 t_y=u_y^0-l_y-u_y^\star-\sum_{x\in C:\,x\to y}t_xq_{xy}\qquad(y\in C).
\end{equation}
To solve these equations we allow twice the leading bounds on the corrections and consider the box
\[
 |t_x|\le4\lambda N\quad(x\in\Rset),\qquad
 0\le t_x\le2u_x^0\quad(x\in C\setminus\Rset).
\]
Throughout the box, at every head $y$,
\begin{equation}\label{incoming}
 \sum_{x\in C:\,x\to y}|t_x|q_{xy}
 \le \frac{4\lambda N}{\lfloor0.4M\rfloor}m_y
     +O(1/n)\sum_{x\to y}z_{xy}=o(u_y^0).
\end{equation}
The first term is controlled by \eqref{head} as in \eqref{outside}. The second uses $u_x^0=O(Z_x/n)$ on $C\setminus\Rset$ and is $O(n^{-4})u_y^0$ by \Lref{ratio}. Thus the right side of \eqref{fix} is $(1+o(1))u_y^0$ on $C\setminus\Rset$ and at most $2\lambda N+O(1)$ in absolute value on $\Rset$. The map preserves the box.

For nonempty $C$ let $c_x>0$ be the upper bound on coordinate $x$. Substituting $t_x=c_x$ in \eqref{incoming} and using $u_y^0=O(c_y)$ yields $\max_{y\in C}\sum_{x\in C:\,x\to y}c_x q_{xy}/c_y=o(1)$. Hence the map in \eqref{fix} is a contraction in the norm $\max_{x\in C}|t_x|/c_x$. Its unique fixed point lies in the box and can be found by solving the linear system.

For $e=x\to y\in P$ with $x\in C$, set $\pi_e=\pi_e^0+\Delta_e+t_xq_{xy}$. For all other edges put $\pi_e=\pi_e^0+\Delta_e$. Paths affect only shares initially at least $\tau/2$, and $|\Delta_e|\le2\lambda\tau$. On $D_x$ we have $\Delta_e=0$ and $|t_xq_{xy}|=O(\lambda\tau)$. All other corrections are nonnegative and $O(z_e/n)$ on light edges. Hence $0\le\pi_e\le1$. Heavy edges and edges leaving $X$ receive no final correction, so $\pi_e\le(1+2\lambda)\tau$ on these edges. In particular, a heavy edge $g$ with $r_g\ge n\tau$ has $\pi_g^0=0$ and lies outside $K$, so $\pi_g=0$.

Combining \eqref{fix}, \eqref{outside} and \eqref{incoming} gives
\[
 N-\sum_{e\in H:\,e\ni v}\pi_e
 =\begin{cases}
 0,&v\in B_*,\\
 (1+o(1))u_v^0,&v\notin B_*.
 \end{cases}
\]
Indeed on $B_*\setminus C$ both the path adjustment and the incoming correction vanish.

\section{Coloring with the first palette}\label{sec:first}
To prove \Lref{core}, we round the shares $\pi_e$ from \Sref{sec:path} to select a subgraph $H_1\subseteq H$ for a proper coloring with the $N=n^{23}$ colors of the first palette. This leaves $U_v=N-d_{H_1}(v)$ free colors at $v$. To reduce the demand on the second palette in \eqref{count}, we set aside three sets of edges from $P\setminus H_1$ for color sharing.
\begin{center}
\small
\begin{tabular}{@{}ccccc l@{}}\toprule
Set & Tail $x$ & Number $b_x$ & Head $y$ & Palette & Use of the color\\\midrule
$S_E$ & $X_E$ & $\lceil2Z_x\rceil$ & $y\notin B_*$ & First & Shared at $x$, free at $y$\\
$S_Y$ & $Y\cap A$ & $U_x$ & $y\in A\cap B$ & First & Shared with light edges at both ends\\
$S_T$ & $X_T$ & $\lceil2Z_x\rceil$ & $y\in B$ & Second & Shared at both ends\\\bottomrule
\end{tabular}
\end{center}

\subsection{How many colors to leave free}
For bitwise rounding, take the least integer $k$ with $2^k\ge D^6$. In an auxiliary network, direct every edge of $H$ from left to right with flow $2^k\pi_e$, retaining the original orientations of $P$ for all other purposes. Complete the circulation with arcs from a source to the left side, from the right side to a sink, and from the sink back to the source. Round to an integral circulation within the floor and ceiling of each arc flow. Dividing the new flow on $e$ by $2^k$ gives $\bar\pi_e$. Each share and each vertex sum changes by less than $2^{-k}$, with integral values preserved. The exponent $6$ ensures $D2^{-k}=o(\rho)$, $2^{-k}=o(\tau)$ and $k=O(\log D)$.

Put $u_v=N-\sum_{e\in H:\,e\ni v}\bar\pi_e$. On $B_*=B\cup(Y\setminus A)$ we have $u_v=0$. Elsewhere, either $g_v\ne0$ and $\max(F_v,Z_v)\ge1$, or $g_v=0$ and $Z_v\ge1/100$ since $v\notin B$. Thus $u_v^0\ge\tau/100$ by \eqref{u0}. The estimates at the end of \Sref{sec:path} now give
\begin{equation}\label{u}
 u_v=(1+o(1))u_v^0\quad(v\notin B_*),\qquad
 0\le u_v\le 2F_v/n+4\tau Z_v\quad(\text{all }v).
\end{equation}
For $x\to y\in P$ with $y\notin B_*$, distribute the deficit evenly over the $u_y$ fractional free colors at $y$ by setting $a_{xy}=z_{xy}/u_y$. Let $a_*=\max a_{xy}$, or zero if there are no such edges. Recall that $s_x=z(E_x^0)\ge0.004\rho Z_x$ for $x\in X_E$. By \Lref{ratio} and \eqref{u},
\begin{equation}\label{small}
 Na_*=O(n^{-3}),\qquad
 \sum_{x\to y}a_{xy}=O(n^{-3})\ (y\notin B_*),\qquad
 \sum_{xy\in E_x^0}a_{xy}u_y=s_x\quad(x\in X_E).
\end{equation}
For $x\in X_E$ we have $Z_x\ge1/100$, so $s_x/a_*=\Omega(nN)$. The two prefix bounds below will control the number of incompatible heavy edges and the total deficit of outgoing edges in $H_1$. We also need a weighted error bound at the heads of candidate edges.

\begin{lemma}\label{bit}
There is a subgraph $H_1\subseteq H$ with $|U_v-u_v|<1$ at each vertex and the following properties.
\begin{enumerate}
\item At each vertex order the heavy edges by nonincreasing $r_g$ and the outgoing edges of $P$ by nonincreasing $z_e$, fixing ties in advance. Every prefix $I$ of either order satisfies
$\big||I\cap H_1|-\sum_{e\in I}\bar\pi_e\big|<1$.
\item For every $x\in X_E$, $\big|\sum_{xy\in E_x^0}a_{xy}(U_y-u_y)\big|\le0.003s_x$.
\end{enumerate}
\end{lemma}
\begin{proof}
Build a tree at each vertex. The root represents all incident edges of $H$, partitioned into heavy edges, outgoing edges of $P$ and incoming edges of $P$. Omit empty parts. In each ordered part split off the last edge successively so that each nonempty prefix forms a subtree. Split the incoming part directly into singletons. Orient trees away from the roots on the left and toward the roots on the right. Each graph edge $e$ joins its two leaves from left to right with flow $\bar\pi_e$. Give each tree arc the total flow of its descendant leaves, ensuring conservation at every nonroot.

For $i=k,\ldots,1$, put $d=2^{-i}$. At each vertex pair up the incident arcs carrying odd multiples of $d$, leaving at most one unpaired. By conservation only roots can have unpaired arcs. These pairings partition the arcs in question into open and closed trails. Independently choose a uniform traversal direction on each trail, adding $d$ to arcs traversed forward and subtracting $d$ on the others. Conservation persists at nonroots. A root total changes only at an unpaired end, where it too is an odd multiple of $d$. Thus each flow and root total rounds to a neighboring multiple of $2d$ without crossing its original floor or ceiling. At the end the graph edges of flow one form $H_1$. Since prefix sums are tree arc flows and vertex sums are root totals, this gives (i) and the bounds on $U_v$.

At the start of a round let $V_v$ be $N$ minus the flow at root $v$. Only endpoints of open trails change $V_v$, by $\pm d$, and then $V_v\ge d$. For $c_v\ge0$ write $R=\sum_v c_vV_v$, $c_*=\max_v c_v$. The increment is $R'-R=\sum_T\alpha_T\varepsilon_T$, with independent fair signs indexed by open trails. Each open trail has two ends and each root is an endpoint at most once, so
\[
 \sum_T\alpha_T^2\le2d^2\sum_{v:\,V_v\ge d}c_v^2\le2d\,c_*R .
\]
Hoeffding's inequality gives $\Pr(|R'-R|>t)\le2\exp(-t^2/(4d\,c_*R))$ when $c_*R>0$. Otherwise the increment vanishes.

For $x\in X_E$ take $R=\sum_{xy\in E_x^0}a_{xy}V_y$. Initially $R=s_x$ by \eqref{small}, and $c_*\le a_*$ by simplicity of $P$. Set $t_i=10^{-3}2^{-\lfloor i/2\rfloor}s_x$. Then $\sum_{i\ge1}t_i=0.003s_x$ and $t_i^2\ge10^{-6}d s_x^2$. Given success in all earlier rounds, $R\le1.003s_x$, so the probability of $|R'-R|>t_i$ is at most $\exp(-\Omega(nN))$. Each event involves $O(D)$ heads, each an endpoint of at most one open trail. Each trail affects $O(D)$ events through its endpoints, since $d_P(v)\le2M$. The dependency degree is $O(D^2)$, so applying the algorithmic local lemma in each round gives (ii).
\end{proof}

\subsection{The remaining candidates}
Delete the edges selected for $H_1$, leaving $E_x=E_x^0\setminus H_1$ for $x\in X_E$ and $T_x=T_x^0\setminus H_1$ for $x\in X_T$. For $x\in X$ order all outgoing edges $e_1,\dots,e_m$ by nonincreasing deficit $z_j=z_{e_j}$ and put $z_{m+1}=0$. By \Lref{bit}, $\delta_j=\sum_{i\le j}(\ind_{\{e_i\in H_1\}}-\bar\pi_{e_i})$ has $|\delta_j|\le1$. Summation by parts gives
\[
 \left|\sum_{i=1}^m z_i(\ind_{\{e_i\in H_1\}}-\bar\pi_{e_i})\right|
 =\left|\sum_{j=1}^m(z_j-z_{j+1})\delta_j\right|\le z_1 .
\]
The bound on outgoing shares from \Sref{sec:path}, $m=O(D)$ and \Lref{cost} give
\[
 \sum_{x\to y:\,xy\in H_1}z_{xy}
 \le (1+2\lambda)\tau Z_x+O(D^{-5})+O(n^{-8})=o(\rho Z_x),
\]
since $\tau=\Theta(n^{-13})$, $\rho=n^{-2}$ and $Z_x\ge1/100$. For $x\in X_T$ this loss is negligible compared with $z(T_x^0)\ge\rho Z_x$. For $x\in X_E$, \Lref{bit} gives $\sum_{xy\in E_x^0}a_{xy}U_y\ge0.997s_x$. Each deletion costs at most $a_{xy}(u_y+1)\le z_{xy}+a_*$. At most $N$ edges are deleted and $Na_*=O(n^{-3})=o(s_x)$. Thus
\begin{equation}\label{cover}
 s'_x:=\sum_{xy\in E_x}a_{xy}U_y\ge0.98s_x\quad(x\in X_E),\qquad
 z(T_x)\ge0.98\rho Z_x\quad(x\in X_T).
\end{equation}

Since $|U_v-u_v|<1$ and $u_v\ge0$, the integer $U_v$ is nonnegative. Hence $\Delta(H_1)\le N$. Fix any proper coloring of $H_1$ with the first palette. For $x\in X_E$ let $C_x$ consist of colors used at $x$ on edges compatible with every edge of $E_x$. A heavy edge $g$ at $x$ is incompatible with at least one candidate exactly when it has $r_g>\min_{xy\in E_x}z_{xy}$. These edges form a prefix of length at most $(1-\kappa)M$ by \eqref{ecand}. Since $\pi_g\le(1+2\lambda)\tau$, at most $(1+2\lambda)(1-\kappa)N+1+O(D^{-5})$ of them lie in $H_1$ by \Lref{bit}. Also $F_x<200Z_x=O(n^{20})$, so $U_x=o(N)$ by \eqref{u}. Consequently
\begin{equation}\label{palette}
 |C_x|\ge N-U_x-(1+2\lambda)(1-\kappa)N-2\ge pN,\qquad p=\kappa/2 .
\end{equation}

\subsection{Which colors to leave free}
Write $A_y$ for the free colors at $y$ in a proper coloring of $H_1$ with the first palette, identified with $\{1,\ldots,N\}$. For $x\in X_E$ measure the availability of $c$ at candidate heads by
\[
 L_x(c)=\sum_{xy\in E_x}a_{xy}\ind_{\{c\in A_y\}},\qquad
 \sum_{c=1}^{N}L_x(c)=\sum_{xy\in E_x}a_{xy}|A_y|=s'_x .
\]
Since $|C_x|\ge pN$, keeping these quantities close to their mean guarantees enough choices in $C_x$, even though $C_x$ itself depends on the coloring.

\begin{lemma}\label{uniform}
There is a proper coloring of $H_1$ with the first palette such that for every $x\in X_E$,
\begin{equation}\label{lone}
 \sum_{c=1}^{N}|L_x(c)-s'_x/N|\le ps'_x/100 .
\end{equation}
\end{lemma}
\begin{proof}
Start with all $N$ colors in one block containing all edges of $H_1$. Repeatedly bisect each block $B'$ of $q=2^i\ge2$ colors and split its edges between the two children $B'^\pm$. Maintain $d_{B'}(y)\le q$ and put $U_{yB'}=q-d_{B'}(y)$. Pair incident edges within each block at each vertex, leaving at most one unpaired, and assign the edges along each resulting trail alternately to the two children. Closed trails have even length by bipartiteness. For each open trail choose the first child independently and uniformly. The two degrees differ by at most one, so both are at most $q/2$, and
\[
 U_{yB'^\pm}=\frac{U_{yB'}\pm\xi_{yB'}}2,\qquad
 \sum_{B':\,|B'|=q}U_{yB'}=U_y .
\]
At even degree $\xi_{yB'}=0$. At odd degree $U_{yB'}\ge1$ and $\xi_{yB'}$ is a fair sign. Each trail choice affects only its endpoint signs. Singleton blocks are matchings, giving a proper coloring.

Fix $x\in X_E$ and put
\[
 m_{B'}=\sum_{xy\in E_x}a_{xy}U_{yB'},\qquad
 V_q=\sum_{B':\,|B'|=q}\left|m_{B'}-\frac{q s'_x}{N}\right|.
\]
We have $V_N=0$ and $m_{\{c\}}=L_x(c)$, so $V_1$ is the left side of \eqref{lone}. Substitution and the triangle inequality give
\begin{equation}\label{increment}
 V_{q/2}-V_q\le
 \sum_{B'}\left|\sum_{xy\in E_x}a_{xy}\xi_{yB'}\right|=:Y_{xq}.
\end{equation}
The right side is the maximum of the signed sums obtained by choosing one sign per block. For fixed block signs, collect terms by open trail to get a linear combination of independent fair signs. Each trail contributes at most two terms since $P$ is simple. The sum of squared coefficients is at most
\[
 2\sum_{B'}\sum_{xy\in E_x:\,U_{yB'}\ge1}a_{xy}^2
 \le2\sum_{xy\in E_x}a_{xy}^2U_y\le2a_*s'_x .
\]
Take $\gamma_q=2^{-\lfloor i/4\rfloor}$, so $\sum_{i\ge1}\gamma_{2^i}=7$ and $\gamma_q^2\ge q^{-1/2}$. Hoeffding's inequality and a union bound over $2^{N/q}$ choices give
\[
 \Pr\left(Y_{xq}>\frac{p\gamma_qs'_x}{800}\right)
 \le\exp\left(\frac{N\log 2}{q}-
             \frac{p^2 s'_x}{4\cdot800^2a_*\sqrt q}\right)
 \le\exp(-\sqrt N),
\]
where $s'_x/a_*=\Omega(nN)$ and $q\le N$. Each event uses at most $N|E_x|=O(D^2)$ trials, each affecting $O(D)$ events through the trail endpoints. Applying the algorithmic local lemma in every round gives $V_1\le7ps'_x/800$. Testing an event only requires evaluating the absolute values in \eqref{increment}.
\end{proof}

\subsection{Using a free color at the head}
Fix the coloring from \Lref{uniform}. To prevent concentration on a few colors, restrict $x\in X_E$ to $C'_x=\{c\in C_x:L_x(c)\le2s'_x/N\}$. By \eqref{palette} and \eqref{lone}, $\sum_{c\in C_x}L_x(c)\ge0.99ps'_x$. Every discarded color satisfies $L_x(c)\le2|L_x(c)-s'_x/N|$, so \eqref{lone} and \eqref{cover} give
\[
 R_x:=\sum_{c\in C'_x}L_x(c)\ge0.97ps'_x\ge0.003p\rho Z_x .
\]
Make $b_x=\lceil2Z_x\rceil$ draws at each $x\in X_E$, independently over all draws and vertices. Each draw takes $(xy,c)$ with probability $a_{xy}/R_x$ for $xy\in E_x$ and $c\in C'_x\cap A_y$. The probabilities sum to one by the definition of $L_x(c)$. A draw of $(xy,c)$ occupies the edge $xy$ and the two vertex-color pairs $(x,c),(y,c)$. A pair used at a tail cannot also be used at a head, since $c$ is used at $x$ and free at $y$ in the fixed coloring. To add all chosen edges simultaneously, we avoid both repeated edges and repeated vertex-color pairs.

\begin{lemma}\label{select}
The draws can be chosen so that no edge and no vertex-color pair is occupied more than once.
\end{lemma}
\begin{proof}
Let $\mu(o)$ be the sum over all draws of the probabilities of occupying $o$. For the three types of objects we obtain
\[
\begin{aligned}
 \mu(xy)&=\frac{b_x a_{xy}}{R_x}|C'_x\cap A_y|
       \le\frac{102(z_{xy}+a_*)}{0.003p\rho},\\
 \mu((x,c))&=\frac{b_x L_x(c)}{R_x}
       \le\frac{3b_x}{pN} &&(c\in C'_x),\\
 \mu((y,c))&\le\sum_{x\in X_E:\,xy\in E_x}\frac{b_xa_{xy}}{R_x}
       \le\frac{102}{0.003p\rho}\sum_{x\to y:\,x\in X_E}a_{xy} &&(c\in A_y).
\end{aligned}
\]
Here we used $a_{xy}U_y\le z_{xy}+a_*$, $L_x(c)\le2s'_x/N$ on $C'_x$, and $b_x\le102Z_x$ from \eqref{demand}. By \Lref{cost} and \eqref{small} the bounds are respectively $O(n^{-6})$, $O(n^{-3})$ and $O(n^{-1})$, all less than $1/100$.

For each pair of draws let the bad event be that they occupy a common object. Conditional on one draw, the sum of its conflict probabilities with all other draws is at most $3/100$. Averaging preserves this bound. Thus each bad event $E$ has neighbors of total probability at most $6/100$, since dependence requires a shared draw. Omit events of probability zero and take $x_E=2\Pr(E)$. Then
\[
 x_E\prod_{E'\sim E}(1-x_{E'})\ge2\Pr(E)(1-12/100)>\Pr(E).
\]
The algorithmic local lemma applies.
\end{proof}
Denote the chosen edges by $S_E$ and give each its chosen color. By \Lref{select}, each shares a color with a compatible edge at the tail and uses a free color at the head, with no conflicts among new edges. Thus the coloring of $H_1\cup S_E$ is feasible.

\subsection{Sharing a color at both ends}
For $v\in A\subseteq\Rset$, we have $d_H(v)=M$ and $k_v=d_P(v)=(1/2+O(\rho))M$. The initial share of each heavy edge is at most $\tau$. By \eqref{drop} and \Lref{bit} applied to the full heavy prefix,
\[
 d_{H_1\cap H_0}(v)
 \le\tau(M-k_v)-0.18\lambda N+1+O(D^{-5})
 \le N/2-0.16\lambda N ,
\]
using \eqref{half}, $\rho=o(\lambda)$ and $\lambda N\to\infty$. On $A\cap B$, $U_v=0$. On $A\cap Y$, \eqref{u} and $F_v=Z_v=O(1)$ give $U_v\le1$. Thus the set $\mathcal L_v$ of colors on light edges of $H_1$ at $v$ has size at least $N/2+0.15\lambda N$. In particular $|\mathcal L_x\cap\mathcal L_y|\ge0.30\lambda N$ for $x,y\in A$.

Put $b_x=U_x$ for $x\in Y$. If $b_x=1$ then $x\in A$ since $Y\setminus A\subseteq B_*$. By \Lref{halves} and \Lref{active}, at least $0.001M-N\ge0.0005M$ type II edges of $D_x$ lead to $A\cap B$ and lie outside $H_1$.

We now select $b_x$ edges at each tail $x\in Y\cup X_T$ so that no vertex of $B$ is used twice as a head. Form a bipartite flow network with supply $b_x$ at each tail, capacity one at each head and unit capacity on the candidate edges. For a fractional solution, each such $x\in Y$ splits one unit equally among the type II edges just found. Each $x\in X_T$ sends $b_xz_{xy}/z(T_x)$ along $xy\in T_x$. By \Lref{cost}, each $y\in B$ receives at most $2n^9$ type II edges and has $Z_y^-=O(n^{-8})h_y$. Since $h_y\le F_y=Z_y<\theta$, \eqref{demand} and \eqref{cover} bound its total inflow by
\[
 \frac{2n^9}{0.0005M}+\frac{102Z_y^-}{0.98\rho}=o(1)<1 .
\]
Flow integrality gives the required selection. Call the edges from $Y$ and $X_T$ respectively $S_Y$ and $S_T$.

The set $S_Y$ is a matching since $U_x\le1$ on $Y$ and its heads lie in $B$, disjoint from $Y$. Give each $xy\in S_Y$ any color in $\mathcal L_x\cap\mathcal L_y$, sharing with a light edge at each end. No conflict arises with $S_E$, since its tails lie in $X_E$ disjoint from $A$, and its heads use colors free in $H_1$. Leave $S_T$ uncolored for now.

\subsection{The remaining demand on the second palette}\label{sec:conclude}
\begin{proof}[Proof of \Lref{core}]
The first palette colors $H^{(1)}=H_1\cup S_E\cup S_Y$. Put $H_2=H\setminus(H^{(1)}\cup S_T)$. By \eqref{count},
\[
 G_v=\Mtwo-d_{H_2}(v)=F_v-Z_v-U_v+b_v+i_v ,
\]
where $b_v,i_v$ count the outgoing and incoming edges of $S_E\cup S_Y\cup S_T$ at $v$, and $b_v=0$ outside $X\cup Y$.

For (i), on $B$ we have $U_v=b_v=0$ and $i_v\le1$. Outside $B$ only $S_E$ can supply incoming edges, so $i_v\le U_v$. The prescribed demands also give $b_v\le2Z_v+1$. Hence $G_v\le F_v+Z_v+1=F_v+O(n^{20})$ everywhere.

For the lower bounds, if $v\in B\cup Y$ then $F_v=Z_v=O(1)$ and $b_v=U_v$, giving $G_v=i_v\ge0$. For all other vertices, \eqref{u} and $U_v<u_v+1$ yield
\[
 G_v>(1-2/n)F_v-(1+4\tau)Z_v-1+b_v .
\]
If $v\in X$, use $b_v\ge2Z_v$. If $F_v\ge200Z_v$, use $1-2/n-(1+4\tau)/200\to0.995$. In either case $G_v>0.994F_v-1$, so integrality gives $G_v\ge0$, and $G_v\ge0.99F_v$ when $F_v\ge n^9$. By the definition of $X$, the remaining vertices satisfy $F_v<200Z_v$, $Z_v<1/2$ and $g_v\ne0$. Then $F_v<100$ and $g_v=F_v-Z_v>-1/2$, so $g_v\ge1$. Thus $u_v\le2F_v/n+4\tau Z_v<1$, whence $U_v\le1$ and $G_v\ge g_v-U_v\ge0$.

For (ii), fix any proper coloring of $H_2$ with the second palette. Add the edges $xy\in S_T$ one at a time, excluding colors free in $H_2$ at either end, colors on incompatible heavy edges, and colors of previously added incident $S_T$ edges. The last restriction costs at most $b_x$ colors since $y\in B$ receives only the current edge. By \eqref{jcand} the total excluded is at most
\[
 G_x+G_y+b_x+\bad_x(z_{xy})+\bad_y(z_{xy})
 \le O(n^{20})+(1-\rho)M<\Mtwo ,
\]
since $F_x<200Z_x=O(n^{20})$, $F_y<\theta$ and $N+n^{20}=o(\rho M)$. At either end a remaining color occurs on exactly one edge of $H_2$, compatible with $xy$, and on no earlier edge of $S_T$. Neither end is large and $d_{S_T}(v)\le b_v+1=O(n^{20})$.

For (iii), $F_v\ge n^9$ implies $v\notin A$, so $v$ meets no edge of $S_Y$. Only outgoing edges of $S_E$ can repeat colors there, accounting for at most $b_v=O(n^{20})$ colors. By \Sref{sec:path}, any heavy edge with $r_g\ge n\tau$ has $\pi_g=0$, preserved by both rounding steps. Thus every other color has load at most $(1+n\tau)/2<0.51$ at $v$.
\end{proof}

\section{Reserving common free colors}\label{sec:second}

A proper coloring of $H_2$ from the second palette leaves exactly $G_v=\Mtwo-d_{H_2}(v)$ colors free at $v$. To prove \Lref{empty}, we choose the coloring and mark free colors for the edges of $Q$ simultaneously. Recall that an edge of $Q$ is \emph{tiny} if its weight is at most $D^{-40}$. Call the other edges of $Q$ \emph{regular}. A vertex may meet arbitrarily many tiny edges. We therefore control the total weight of those that lose too many common colors and set them aside for the first palette.

\subsection{How many colors to reserve}

For edges of weight at most $1/j$, we can allow up to $j$ edges of each color at each vertex. For the lightest edges we bound the load directly. Partition $Q$ by weight and assign each edge an auxiliary weight $\alpha_e$ as follows.
\[
\begin{array}{c@{\qquad}ccc}
 \toprule
 \text{Class}&Q_2&Q_3&Q_0\\ \midrule
 w_e &(1/3,1/2]&(1/5,1/3]&(0,1/5]\\
 \alpha_e &1/2&1/3&5w_e/3\\ \bottomrule
\end{array}
\]
To see why the cutoff is $1/5$, suppose first that $Q_0$ ends at $s\in(0,1/3)$. Rounding by \Lref{round} can add $2s$ to a load, so we charge $w_e/(1-2s)$ for $e\in Q_0$. For $e\in Q_3$ the charge $1/3$ is at most $w_e/(3s)$. Equating the factors $1/(1-2s)$ and $1/(3s)$ gives $s=1/5$ and $\alpha_e\le 5w_e/3$ in all three classes.

We mark colors at the endpoints of edges of $Q$ and at all large vertices. A mark of type $j$ at $v$ reserves a color for edges of $Q_j$ at $v$. Each such $v$ has $F_v\ge n^9$ and $G_v\ge0.99F_v$ by \Lref{core}. For $j\in\{0,2,3\}$, let
\[
 N_j(v)=\{u:uv\in Q_j\},\qquad
 x_{vj}=\sum_{u\in N_j(v)}\alpha_{uv},\qquad
 t_{vj}=\left\lceil 1.1x_{vj}+\frac{F_v}{48}\right\rceil .
\]
Since $Q$ is simple, $x_{vj}$ counts each incident edge of $Q_j$ once. Reserving $t_{vj}$ colors for $Q_j$ keeps the average charge below $10/11$ and guarantees a large intersection even for sparse classes, as quantified in \eqref{largeproduct}. By \eqref{product},
\begin{equation}\label{budget}
 \sum_jt_{vj}\le \frac{11}6 W_{vQ}+\frac{F_v}{16}+3
          \le\frac{47}{48}F_v+3<0.99F_v\le G_v .
\end{equation}

We use a common set of $m$ colors for marking. Let $A_{vj}$ be the free colors marked $j$ at $v$ and put $p_{vj}=t_{vj}/m$. Independent uniform sets of the prescribed sizes would give $uv\in Q_j$ an expected $mp_{uj}p_{vj}$ common colors. The next lemma nearly attains this bound while controlling the load. Indeed, if each common color receives a share $1/(mp_{uj}p_{vj})$ of $uv$, the auxiliary load of $c\in A_{vj}$ at $v$ is the left side of \eqref{goalR} divided by $t_{vj}$.

\begin{lemma}\label{labels}
There is a proper coloring of $H_2$ from the second palette and a subset of $m\ge(127/128)\Mtwo$ colors in that palette from which each vertex $v$ requiring marks receives pairwise disjoint sets $A_{vj}$ of $t_{vj}$ free colors. There is a set $Q^*\subseteq Q_0$ of tiny edges with $\sum_{e\in Q^*:\,e\ni v}w_e\le1/10$ at every vertex such that
\begin{align}
 |A_{uj}\cap A_{vj}| &\ge0.99mp_{uj}p_{vj} &&(uv\in Q_j\setminus Q^*),\label{goalP}\\
 \sum_{u\in N_j(v)}\frac{\alpha_{uv}}{p_{uj}}\ind_{\{c\in A_{uj}\}}
                &\le0.93t_{vj} &&(\text{every }v,j,c).\label{goalR}
\end{align}
In \eqref{goalR}, $v$ ranges over vertices requiring marks, $j\in\{0,2,3\}$, $c$ ranges over the $m$ colors and the sum includes edges of $Q^*$.
\end{lemma}

\begin{proof}
We partition the colors into blocks, then repeatedly split each block in half, distributing its edges and marks between the two halves. For this purpose take
$q_0=2^{\lfloor\log_2(\Mtwo/128)\rfloor}$, $b=\lfloor\Mtwo/q_0\rfloor$, $m=bq_0$ and $r=\Mtwo-m$. The first $m$ colors form $b$ blocks of size $q_0$. The last $r<q_0$ colors are for $H_2$ alone. The choice of $128$ ensures that the remaining fraction of free colors still covers \eqref{budget}, since $(m/\Mtwo)\cdot0.99\ge(127/128)\cdot0.99>47/48$.

Round the share $r/\Mtwo$ on every edge of $H_2$ by the circulation method of \Sref{sec:first}. The resulting $H'\subseteq H_2$ has degree $\lfloor rd_{H_2}(v)/\Mtwo\rfloor$ or $\lceil rd_{H_2}(v)/\Mtwo\rceil$ at $v$. Thus $\Delta(H')\le r$ and $\Delta(H_2\setminus H')\le m$. Properly color $H'$ with the last $r$ colors. By \eqref{budget} and $F_v\ge n^9$, the number of free colors among the first $m$ at each vertex requiring marks will be
\[
 G_v^*=m-d_{H_2\setminus H'}(v)\ge(m/\Mtwo)G_v-1\ge0.981F_v\ge\sum_j t_{vj}.
\]

At each vertex of $H_2\setminus H'$, group the incident edges into sets of $b$, with at most one smaller set. Split the vertex into one copy per set. A proper $b$-edge-coloring of the resulting graph by K\H{o}nig's theorem assigns each color class to one block. Each copy of degree $b$ contributes once to each block, so after merging the copies the block degrees $d_B(v)$ differ by at most one and are at most $q_0$.

Block $B$ thus has $g_{vB}=|B|-d_B(v)$ free positions at $v$. List the $t_{vj}$ marks of each type consecutively, filling the remaining positions with dummy marks. Vertices requiring no marks use only dummies. Distribute the list cyclically among the blocks in decreasing order of $g_{vB}$, continuing across type boundaries. This fills each block exactly and balances the counts $g^j_{vB}$ of each type to within one. Since $q_0>\Mtwo/256$, for each real type
\[
 |g^j_{vB}-q_0p_{vj}|\le1,\qquad
 q_0p_{vj}=\frac{q_0}{m}t_{vj}\ge\frac{n^9}{256\cdot48}.
\]

\para{Splitting the edges and marks.}
For $q=2^i\ge2$, split each current block $B$ of size $q$ into equal halves $B^+,B^-$. As in the proof of \Lref{uniform}, pair incident edges within $B$ at each vertex and assign edges alternately along each resulting trail. On each open trail an independent fair coin chooses the half for the first edge. The numbers of free positions in the halves differ by at most one.

At each vertex split each type of mark, including dummies, as evenly as possible. Pair the types of odd multiplicity. For each pair an independent fair coin assigns the two extra marks to opposite halves. An unpaired type remains precisely when $g_{vB}$ is odd. Put its extra mark in the half with more free positions. Fix all pairings and unpaired types before tossing any coins. Both halves are then filled exactly, with
\[
 g^j_{vB^\pm}=(g^j_{vB}\pm\xi^j_{vB})/2,
 \qquad \xi^j_{vB}=g^j_{vB^+}-g^j_{vB^-}\in\{-1,0,1\}.
\]
Each nonzero sign is determined by one fair coin, and a coin affects at most two vertices. If $uv\in Q_j$ and the same coin determines both nonzero signs, then $u,v$ are the ends of an open trail. They lie in opposite parts, so the trail has odd length. Its first and last edges go to the same half, leaving the extra free position in the other half at both ends. Thus $\xi^j_{uB}\xi^j_{vB}=1$.

\para{Losses in one round.}
To track the two sides of our marking problem, put
\[
 I_{uv}=\sum_{|B|=q}\frac{g^j_{uB}g^j_{vB}}q\quad(uv\in Q_j),\qquad
 \Lambda_{vj}(B)=\sum_{u\in N_j(v)}\frac{\alpha_{uv}g^j_{uB}}{q p_{uj}} .
\]
At $q=1$, $g^j_{v\{c\}}=\ind_{\{c\in A_{vj}\}}$, so these quantities become the left sides of \eqref{goalP} and \eqref{goalR}. Initially each count differs from $q_0p_{vj}$ by at most one, and $q_0p_{vj}\to\infty$ uniformly. Hence
\[
 I_{uv}\ge(1-10^{-3})^2mp_{uj}p_{vj},\qquad
 \Lambda_{vj}(B)\le1.001x_{vj}.
\]
Write $\Lambda_{vj}=\Lambda^{\rm reg}_{vj}+\Lambda^{\rm sm}_{vj}$ for the contributions of regular and tiny edges. Set $\eta=10^{-3}$ and $b_q=2^{-\lfloor i/2\rfloor}$. With $I'_{uv}$ denoting the value after the split, our targets are
\begin{align}
 I'_{uv}&\ge(1-\eta b_q)I_{uv},\label{stepP}\\
 |\Lambda^{\rm reg}_{vj}(B^\pm)-\Lambda^{\rm reg}_{vj}(B)|
                       &\le\eta b_qt_{vj}.\label{stepR}
\end{align}
We enforce \eqref{stepR} for every $v,j,B$ and \eqref{stepP} for every regular edge. A tiny edge becomes exceptional at its first failure of \eqref{stepP} in an accepted split. More precisely, start with $Q^*[q_0]=\varnothing$ and update only after resampling for the round has ended, setting
\begin{equation}\label{def:qstar}
 \begin{aligned}
 Q^*[q/2]&=Q^*[q]\cup
 \{uv\in Q\setminus Q^*[q]: w_{uv}\le D^{-40},\ I'_{uv}<(1-\eta b_q)I_{uv}\},\\
 Q^*&=Q^*[1].
 \end{aligned}
\end{equation}
We stop testing exceptional edges for \eqref{stepP} but still count them in $\Lambda^{\rm sm}$. In each round we also require that the weight of newly exceptional edges at each vertex and the absolute change of $\Lambda^{\rm sm}$ from each block to each half be $O(D^{-2})$.

The choice of $b_q$ gives $\sum_{i\ge1}b_{2^i}=3$ to bound cumulative losses and $qb_q^2\ge1$ for concentration. If all previous rounds met the requirements, then for edges still under consideration and all marked vertices,
\begin{equation}\label{inv}
 \begin{aligned}
 I_{uv}&\ge(1-10^{-3})^2(1-3\eta)mp_{uj}p_{vj}\ge0.99mp_{uj}p_{vj},\\
 \Lambda_{vj}(B)&\le1.001x_{vj}+0.003t_{vj}+O(D^{-2}\log D)\le0.93t_{vj}.
 \end{aligned}
\end{equation}
Indeed, $\prod_q(1-\eta b_q)\ge1-3\eta$. For the second bound, sum the changes along the ancestors of $B$ and use $1.001/1.1+0.003<0.93$.

\para{Failure probabilities.}
Fix the previous rounds and all current pairings. Substitution gives
\[
 \begin{aligned}
 q(I'_{uv}-I_{uv})&=\sum_{|B|=q}\xi^j_{uB}\xi^j_{vB},\\
 q\bigl(\Lambda_{vj}(B^\pm)-\Lambda_{vj}(B)\bigr)
       &=\pm\sum_{u\in N_j(v)}(\alpha_{uv}/p_{uj})\xi^j_{uB}.
 \end{aligned}
\]
In the first sum, a nonzero term requires $g^j_{uB}g^j_{vB}\ge1$, so there are at most $qI_{uv}$ such terms. They are independent across blocks. Each equals $1$ for a shared coin and is a fair sign otherwise. This remains true after conditioning on all coins determining the type-$j$ signs at $v$, a fact used in Appendix~\ref{app:tiny}.

Restrict the second sum to regular edges. If any occur, let $p_*$ be the minimum of the corresponding $p_{uj}$. Combine terms determined by the same coin, at most two per coin, and call the resulting coefficients $a_i$. A nonzero sign requires $g^j_{uB}\ge1$. Since $\alpha_{uv}\le1$,
\[
 \sum_i a_i^2\le 2\sum_{\substack{u:\,uv\in Q_j\\uv\ \mathrm{regular}}}
       \frac{\alpha_{uv}g^j_{uB}}{p_{uj}p_*}
 =\frac{2q\Lambda^{\rm reg}_{vj}(B)}{p_*}
 \le\frac{2qt_{vj}}{p_*}.
\]
Hoeffding's inequality bounds the failure probabilities of \eqref{stepP} for a fixed edge still under consideration and of \eqref{stepR} for a fixed $v,j,B$, respectively, by
\[
 \exp(-\eta^2qb_q^2 I_{uv}/2),\qquad
 2\exp(-\eta^2qb_q^2t_{vj}p_*/4).
\]
The latter probability is zero if no regular edge occurs. By \eqref{product} and $m\le M=\Theta(n^{36})$,
\begin{equation}\label{largeproduct}
 mp_{uj}p_{vj}=\frac{t_{uj}t_{vj}}m
       \ge\frac{F_uF_v}{48^2m}=\Omega(n)\qquad(uv\in Q_j).
\end{equation}
Thus $I_{uv}=\Omega(n)$ by \eqref{inv}, and $t_{vj}p_*=\Omega(n)$ whenever defined. Since $qb_q^2\ge1$ and $n/\log D\to\infty$, both probabilities are at most $D^{-1000}$.

Appendix~\ref{app:tiny} groups tiny edges by weight and shows that the two $O(D^{-2})$ requirements can be met together with \eqref{stepP} for regular edges and \eqref{stepR} for all $v,j,B$. Thus \eqref{inv} holds inductively. After $\log_2q_0$ rounds the exceptional weight at each vertex is $O(D^{-2}\log D)<1/10$. Each singleton block has maximum degree at most one, so its color, together with the coloring of $H'$, gives a proper coloring of $H_2$. The marks now specify the sets $A_{vj}$, and \eqref{inv} gives \eqref{goalP} and \eqref{goalR}.
\end{proof}

\subsection{Choosing a color for each edge}

We use the following rounding argument to choose one color per edge of $Q_0\setminus Q^*$ and to retain several options per edge of $Q_2$ and $Q_3$ for a matching. The lemma extends the counting argument of Gajjala and Khan~\cite[Lemma~A.3]{gk} to integral group sums.

\begin{lemma}\label{round}
Let variables in $[0,1]$ be partitioned into groups with integral sums. Suppose each variable occurs in at most $k$ additional linear forms, all with coefficients in $[0,a]$. The variables can be rounded to $0$ or $1$, preserving group sums and integral coordinates, so that each form increases by at most $ka$. For rational data this takes polynomial time.
\end{lemma}
\begin{proof}
If $ka=0$, round each group independently. Otherwise suppose $\ell>0$ fractional coordinates $x_i$ remain in $s$ groups. Their sum in each such group is a positive integer, so $\sum_i(1-x_i)\le\ell-s$. Drop any row whose coefficients satisfy $\sum_i a_i(1-x_i)\le ka$, since this bounds its possible increase. These sums total at most $ka(\ell-s)$ over all rows. Fewer than $\ell-s$ rows remain. Together with the $s$ group equations they admit a nonzero null vector. Move along it until a coordinate reaches $0$ or $1$, fix all integral coordinates and repeat. Each row keeps its original value until dropped.

After clearing denominators one may take integer directions given by minors of the original constraint matrix. Each step multiplies the common denominator by at most the absolute value of a nonzero direction entry. Determinant bounds and the linear number of steps give polynomial bit complexity.
\end{proof}

\begin{proof}[Proof of \Lref{empty}]
Take the coloring and marks of \Lref{labels}. For $e=uv\in Q_j\setminus Q^*$ assign color $c$ the share
\[
 f(e,c)=\frac{1.04m}{t_{uj}t_{vj}}\ind_{\{c\in A_{uj}\cap A_{vj}\}} .
\]
Each share is $O(1/n)$ by \eqref{largeproduct}. The marks at $v$ are disjoint across classes, so at most one class contributes to any color there. By \eqref{goalP} and \eqref{goalR},
\[
 \sum_c f(e,c)\ge1.04\cdot0.99=1.0296,\qquad
 \sum_{\substack{e\ni v\\e\in Q\setminus Q^*}}\alpha_e f(e,c)
                  \le1.04\cdot0.93=0.9672 .
\]
The factor $1.04$ gives each edge total share above $1.01$ while keeping every auxiliary load below one.

For $e\in Q_0\setminus Q^*$ put $y(e,c)=f(e,c)/\sum_{c'}f(e,c')$. Since $w_e=3\alpha_e/5$, the fractional load at each vertex and color is at most $3/5$. Apply \Lref{round} with one group per edge and one additional form per vertex and color. Each variable occurs at the two endpoints with coefficient at most $1/5$. Thus each edge gets one color and each load is at most $3/5+2/5=1$.

Treat $Q_2$ and $Q_3$ separately. For $Q_j$, give each color $j$ slots, each with share $f(e,c)/j$ for edge $e$. Since $\alpha_e=1/j$, the total share of each slot at each vertex is at most one. Set $U=\lfloor\sqrt n\rfloor$, $k=\lfloor1.01U\rfloor$, so $U\to\infty$ and $U=o(n)$. Scale all shares of $e$ by $k/\sum_c f(e,c)\le U$. Each is now $O(U/n)<1$. Apply \Lref{round} with one group per edge and one additional form per vertex and slot. Each edge retains exactly $k$ slots and each slot is retained on at most $U+2$ edges at a vertex.

For each slot $a$ retained by $e=uv$, form the triple $\{x_e,(u,a),(v,a)\}$. These triples form a bipartite hypergraph with one vertex on the left and two on the right in each triple. Left vertices $x_e$ have degree $k$ and right vertices $(v,a)$ have degree at most $U+2$. A left and a right vertex determine the edge and slot, and two right vertices determine at most one triple by simplicity of $Q$. Hence the maximum codegree is at most one. For large $n$, $k\ge1.005(U+2)$ and $1\le(U+2)^{1-1/2}$. The algorithm of Gajjala and Khan~\cite[Proposition~C.3]{gk} with degree parameter $U+2$, $\eta=0.005$ and $\zeta=1/2$ gives a matching covering the left side. Each vertex uses each slot at most once, so each color occurs there at most $j$ times. The load is at most one since $w_e\le1/j$.

At a large vertex $v$, all free colors left unmarked remain available for $R$. By \eqref{budget} and $W_{vQ}+W_{vR}\le F_v/2$,
\[
 \begin{aligned}
 G_v-\sum_j t_{vj}
 &\ge0.99F_v-\frac{11}6 W_{vQ}-\frac{F_v}{16}-3\\
 &\ge\frac{11}6W_{vR}+\left(0.99-\frac{47}{48}\right)F_v-3
 \ge\frac{11}6W_{vR}+0.007F_v .
 \end{aligned}
\]
The last step uses $0.99-47/48>0.007$ and $F_v>n^{28}$.
\end{proof}

\section{The algorithm and its running time}\label{sec:alg}
Let $s$ be the bit length of the input edge list, with rational weights given by binary numerators and denominators. Merge parallel edges where possible and select $P$ as in \Sref{sec:overview}. Sections~\ref{sec:class}--\ref{sec:first} construct the first coloring and determine $H_2$ and $S_T$. Use \Sref{sec:second} to color $H_2\cup(Q\setminus Q^*)$, then complete the coloring in the order of \Sref{sec:finish} and undo the mergers.

\para{Size of the constructions.}
After deleting isolated vertices, the numbers of vertices and edges and the value of $M$ are all $O(s)$. The merged weights have polynomial bit length since the product of the input denominators is a common denominator. We can find $n$ by comparing $2^{36i}$ with $D$. In Appendix~\ref{app:tiny} only nonempty weight classes are needed. The index $a$ of the class containing $e$ satisfies $a\le\log_2(1/w_e)=O(s)$. We compute $B_t$ by comparing integer squares, without creating $B_t$ dummy objects.

The path network has $O(M|V(G)|)$ edges. We use the polynomial-time algorithm of~\cite{ikn} for the integral free multiflow. The rational system \eqref{fix} has a unique solution. After clearing denominators, determinant bounds give polynomial bit length for its coordinates. Integral circulations, bipartite matchings and proper edge colorings of bipartite multigraphs can all be found in polynomial time. \Lref{round} bounds the bit complexity of rounding the group sums. The triples in \Sref{sec:second} can be listed explicitly, and the matching algorithm of~\cite[Proposition~C.3]{gk} runs in expected polynomial time for the fixed parameters used here.

\para{Random choices.}
Bitwise rounding and palette bisection each take $O(\log D)$ rounds. Conditional on the previous rounds, there are polynomially many bad events. Since $x_E\le1/2$ in each application of the algorithmic local lemma, the expected number of resamplings in a round is at most $\sum_E x_E/(1-x_E)\le\sum_E1$. The events can be tested in polynomial time using rational arithmetic. For instance, we evaluate the sum of absolute values in \eqref{increment} directly, without enumerating sign choices.

To sample a finite rational distribution, write its probabilities as $a_i/L$ and partition $\{0,\ldots,L-1\}$ into intervals of sizes $a_i$. Draw $\lceil\log_2 L\rceil$ fair bits and repeat if the resulting integer is at least $L$. Each attempt succeeds with probability greater than $1/2$. The product of the denominators suffices for $L$ and has bit length at most the sum of their bit lengths. This proves the expected polynomial running time in \Tref{main}.

\para{An additive bound for all $D$.}
For any $D>0$, $\lceil4D\rceil$ colors suffice. First color the heavy edges properly, which is possible since $d_{H_0}(v)<2D$ at every vertex. Then insert the light edges greedily. A color blocking a light edge at one end has load greater than $1/2$ there, so the two ends together block fewer than $4D$ colors. Using this bound for $D<D_0$ and \Tref{main} for $D\ge D_0$ gives $\Ow(G)\le2D+O(1)$ for all $D$.

\section{Simple bipartite graphs attaining the bound}\label{sec:lower}
We adapt the double count of Gajjala and Khan~\cite[Proposition~5.1]{gk} to arbitrarily large weighted degrees. In any putative $m$-coloring, we force the $m$ light edges at a vertex $u$ to use all $m$ colors. An additional edge at $u$ is incompatible with each of them.

\begin{proof}[Proof of \Tref{sharp}]
Fix an integer $m\ge3$. Give the $m$ light edges at $u$ weight $t=1/2-s$, where $0<s<1/2$. Give one more edge at $u$ and $m-1$ edges at the other end of each light edge weight $1-t+\varepsilon$. To balance the weighted degrees at the ends of a light edge, first set $\varepsilon=0$. Solving $mt+1-t=t+(m-1)(1-t)$ gives
\[
 s=\frac{1}{4m-6},\qquad
 D_*=\frac m2+(m-2)s=\frac m2+\frac14-\frac s2 ,
\]
where $D_*$ is the common weighted degree. Now take $0<\varepsilon<s/(2m)$. This makes a light edge incompatible with an edge of weight $1-t+\varepsilon$ while keeping the increase in weighted degree below $s/2$.

We need to distribute $m(m-1)$ heavy edges among $q$ vertices with at most $m-2$ at each. Take $q=\lceil m(m-1)/(m-2)\rceil=\max\{6,m+2\}$. The right side consists of $u,r_1,\ldots,r_q$. The left side consists of $v,a_1,\ldots,a_m$ and $q-m+1$ auxiliary vertices $z_j$. Use the following edges.
\begin{center}
\begin{tabular}{lll}\toprule
Left vertex & Edges to $u$ & Edges to $\{r_1,\ldots,r_q\}$\\\midrule
$v$ & One of weight $1-t+\varepsilon$ & None\\
Each $a_i$ & One of weight $t$ & $m-1$ of weight $1-t+\varepsilon$\\
Each $z_j$ & None & $m$ of weight $1/2+\varepsilon$\\\bottomrule
\end{tabular}
\end{center}
For the last column, process all $a_i$ first and then all $z_j$, taking successive neighbors in cyclic order $r_1,\ldots,r_q$ and continuing where the previous vertex left off. Each left vertex takes at most $m\le q$ neighbors, so the graph is simple. Since $m(m-1)+(q-m+1)m=mq$, each $r_i$ has degree $m$. The number $b_i$ of its neighbors among the $a_j$ is at most $\lceil m(m-1)/q\rceil\le m-2$. Hence
\[
\begin{aligned}
 d_w(u)&=D_*+\varepsilon,& d_w(a_i)&=D_*+(m-1)\varepsilon,\\
 d_w(r_i)&=m/2+b_i s+m\varepsilon\le D_*+m\varepsilon,&
 d_w(z_j)&=m/2+m\varepsilon .
\end{aligned}
\]
As $d_w(v)\le1$, this gives $m/2<D_*<D\le D_*+m\varepsilon<m/2+1/4$.

At each $a_i,r_i,z_j$ the $m$ incident edges are pairwise incompatible. In a feasible $m$-coloring each color would occur exactly once at every such vertex. Fix a color. Of its $q$ occurrences at the $r_i$, precisely $q-m+1$ come from the $z_j$, leaving $m-1$ from the $a_i$. But the color occurs $m$ times at the $a_i$, so its remaining occurrence must be on a light edge to $u$. Thus all $m$ colors occur on light edges at $u$. Since $w_{vu}+t=1+\varepsilon$, none is available for $vu$. Conversely, the ordinary maximum degree is $m+1$, so K\H{o}nig's theorem gives $\Ow(G)=m+1=\lceil2D\rceil$.
\end{proof}

Taking $m=2k-1$ gives $k-1/2<D<k-1/4$ and $\Ow(G)=2k>2\lceil D\rceil-1$. Thus the proposed bound for nonintegral $D$ in~\cite{fs} fails for arbitrarily large $D$. For every $m\ge3$, taking $\varepsilon=s/(4m)$ gives
\[
 \Ow(G)-2D\ge m+1-2(D_*+m\varepsilon)=\frac12+\frac1{8m-12}.
\]
These examples rule out the additive constant $1/2$ but leave open the possibility of a uniform bound $2D+1/2+o(1)$.

\appendix
\section{Controlling the total weight of tiny edges}\label{app:tiny}

We prove the one-round estimate used in \Lref{labels}. Fix the previous rounds and the current pairings, and assume \eqref{inv}. A \emph{regular event} is a failure of \eqref{stepP} on a regular edge or of \eqref{stepR} for one choice of $v,j,B$. Each has probability at most $D^{-1000}$. For tiny edges we need an estimate insensitive to the number of edges at a vertex.

At each vertex $v$, for $t=D^{-40}2^{-a}$, $a=0,1,\ldots$, consider only nonempty weight classes
\[
 T=\{u:uv\in Q,\ t/2<w_{uv}\le t\},\qquad
 l=|T|,\qquad B_t=\lceil t^{-1/2}\rceil .
\]
Let $Y$ count the edges from $v$ to $T$ that are still under consideration and fail \eqref{stepP} in this round. Write $\Lambda^{(t)}_{v0}$ for the part of $\Lambda^{\rm sm}_{v0}$ indexed by $T$, including previously exceptional edges. Require
\begin{align}
 Y&\le D^{-3}(l+B_t),\label{tiny:count}\\
 |\Lambda^{(t)}_{v0}(B^\pm)-\Lambda^{(t)}_{v0}(B)|
      &\le D^{-3}t(l+B_t)\qquad(\text{every current block }B).\label{tiny:load}
\end{align}
For each $v,t$, combine all failures of these requirements into one \emph{class event}. The allowance $B_t$ gives concentration even for small classes at little cost in total weight, since
\[
 B_t\ge D^{20},\qquad
 \sum_t t B_t\le\sum_{a\ge0}(D^{-20}2^{-a/2}+D^{-40}2^{-a})=O(D^{-20}).
\]

Condition on the coins determining the type-$0$ signs at $v$ in all blocks. By the conditional estimate in \Sref{sec:second}, the conditional expectation of $Y$ is at most $lD^{-1000}$. At most $ml$ other coins matter, each affecting at most two neighbors. As $Q$ is simple, changing one coin changes $Y$ by at most two. The bounded differences inequality bounds the conditional probability of failure in \eqref{tiny:count} by
\[
 \exp\left(-\frac{2[D^{-3}(l+B_t)-lD^{-1000}]^2}{4ml}\right)
    \le\exp(-c_1 D^{-7}(l+B_t))
\]
for an absolute $c_1>0$, using $m\le3D$. If no random coins remain, failure is impossible. Averaging gives the same bound unconditionally. We still include the coins at $v$ when forming the dependency graph.

For \eqref{tiny:load}, use all coins without conditioning. The change is
\[
 \Lambda^{(t)}_{v0}(B^\pm)-\Lambda^{(t)}_{v0}(B)
      =\pm\sum_{u\in T}\frac{5w_{uv}}{3qp_{u0}}\xi^0_{uB}.
\]
Each coefficient is at most $5Dt$ since $1/p_{u0}\le m\le3D$. Combining at most two terms per coin gives a sum of squared coefficients at most $50lD^2t^2$. The two halves have opposite changes, so the probability of failure for one block is at most
\[
 2\exp\left(-\frac{D^{-6}t^2(l+B_t)^2}{100lD^2t^2}\right)
 \le 2\exp(-D^{-8}(l+B_t)/100).
\]
Since $B_t\ge D^{20}$, summing over at most $m$ blocks and adding the failure probability for \eqref{tiny:count} bounds the probability of each class event by
\begin{equation}\label{tiny:tail}
                         \exp(-D^{-9}(l+B_t)).
\end{equation}

We apply the algorithmic local lemma of \Sref{sec:path}, joining events that share a coin. To allow for the product over neighbors in the local lemma, set
\[
 x_E=\begin{cases}
 D^{-300},&E\text{ is a regular event},\\
 \exp(-D^{-10}(l+B_t)),&E\text{ is a class event at }v,t.
 \end{cases}
\]
Each coin affects at most two vertices in one block. A vertex meets at most $D^{41}$ regular edges, so a coin occurs in $O(1+D^{41})$ regular events. For each $t$ it can occur in class events only at the affected vertices and their neighbors in the corresponding weight class, at most $2D/t$ neighbors per vertex. The sum of $x_E$ over all events involving a given coin is therefore at most
\[
 O\big((1+D^{41})D^{-300}\big)
 +O\left(\sum_{a\ge0}(1+D/t)\exp(-D^{-10}t^{-1/2})\right)
 \le D^{-200}.
\]
Indeed, $D^{-10}t^{-1/2}=D^{10}2^{a/2}$. The first term of the series is $(1+D^{41})\exp(-D^{10})$, and the ratio of successive terms is at most $2\exp(-(\sqrt2-1)D^{10})\le1/2$.

A regular event uses $O(D^{41}+D)$ coins, so its neighbors have total parameter $o(1)$ and
\[
 x_E\prod_{E'\sim E}(1-x_{E'})\ge D^{-300}/2\ge\Pr(E).
\]
A class event uses at most $m(l+1)=O(D(l+1))$ coins. Since $\log(1-x)\ge-2x$ for $0\le x\le1/2$,
\[
 \begin{aligned}
 x_E\prod_{E'\sim E}(1-x_{E'})
 &\ge\exp\bigl(-D^{-10}(l+B_t)-O(D^{-199}(l+1))\bigr)\\
 &\ge\exp\bigl(-D^{-9}(l+B_t)\bigr)\ge\Pr(E).
 \end{aligned}
\]
We may therefore resample until no bad event occurs, then update the exceptional set by \eqref{def:qstar}.

Finally let $l_t$ denote the size of the class at $v$ indexed by $t$. We have $\sum_t t l_t\le2d_w(v)\le2D$. By \eqref{tiny:count} and \eqref{tiny:load}, both the newly exceptional weight at $v$ and the absolute change of $\Lambda^{\rm sm}_{v0}$ for each half are bounded by
\[
 D^{-3}\sum_t t(l_t+B_t)\le D^{-3}\bigl(2D+O(D^{-20})\bigr)=O(D^{-2}).
\]
Over $O(\log D)$ rounds the cumulative error is still $o(1)$. The cutoff $D^{-40}$ ensures both $B_t\ge D^{20}$ and the polynomial bound on the number of regular edges per vertex.

\bigskip
\para{Funding.} Jialin He is supported in part by the National Natural Science Foundation of China (Grant Nos.~12601663 and 12626209) and the Science and Technology Commission of Shanghai Municipality (Grant No.~22DZ2229014).

\para{Remark.} The authors used OpenAI's ChatGPT to help develop and check the arguments and to prepare the English manuscript.


\begin{thebibliography}{9}
\small\raggedright
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem{fs} U.~Feige and M.~Singh.
\href{https://doi.org/10.1007/978-3-540-87744-8_34}{Edge coloring and decompositions of weighted graphs}.
In \emph{Algorithms---ESA 2008}, Lecture Notes in Computer Science, vol.~5193, Springer, 2008, 405--416.
\bibitem{gk} R.~Gajjala and A.~Khan.
\href{https://arxiv.org/abs/2611.03190v1}{Asymptotically optimal weighted edge colorings via local bin packing}.
\mbox{arXiv:2611.03190v1}, 2026.
\bibitem{ikn} T.~Ibaraki, A.~V.~Karzanov and H.~Nagamochi.
\href{https://alexander-karzanov.net/Publications/96-98_LOVACHER.pdf}{A fast algorithm for finding a maximum free multiflow in an inner Eulerian network and some generalizations}.
\emph{Combinatorica} \textbf{18} (1998), \mbox{61--83}.
\bibitem{mt} R.~A.~Moser and G.~Tardos.
\href{https://doi.org/10.1145/1667053.1667060}{A constructive proof of the general Lov\'asz local lemma}.
\emph{J. ACM} \textbf{57} (2010), no.~2, Article~11, 1--15.
\end{thebibliography}
\end{document}